\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=27mm,bottom=27mm,left=28mm,right=28mm,headheight=22pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,enumitem,fancyhdr,xcolor}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage[unicode=true,bookmarksnumbered=true,hypertexnames=false]{hyperref}
\definecolor{ink}{HTML}{152C41}
\definecolor{sea}{HTML}{00635C}
\definecolor{rulegray}{HTML}{A9BAC3}
\hypersetup{pdftitle={Simultaneous Height Assignments on Trees and a Counterexample to Erd\H{o}s Problem 910(i)},
pdfauthor={Justin Du},pdfsubject={General topology and dimension theory},pdfkeywords={connected sets, homeomorphisms, non-cut points, trees, Lean},
colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle=true}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height \headrulewidth\hfill}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt,parsep=1pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\N}{\mathbb N}
\newcommand{\ccont}{\mathfrak c}
\newcommand{\A}{\mathcal A}

\newcommand{\Orb}{\mathcal O}

\newcommand{\OO}{\mathcal U}

\newcommand{\cl}[1]{\overline{#1}}

\newcommand{\ind}{\operatorname{ind}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\cov}{\operatorname{cov}}

\newcommand{\lean}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\fig}[3]{\begin{figure}[tbp]\centering
\includegraphics[width=.99\linewidth]{#1.pdf}
\caption{\small #2}\label{#3}\end{figure}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Simultaneous height assignments on trees}{title}
\begin{center}
{\LARGE\bfseries\color{ink}Simultaneous Height Assignments on Trees\\[4pt]
and a Counterexample to Erd\H{o}s Problem 910(i)\par}
\vspace{11pt}
{\large Justin Du\par}
\vspace{5pt}
{\small December 2026\par}
\end{center}
\begin{abstract}
We construct, without the continuum hypothesis, a connected subset of
Euclidean three-space with more than one point that is homeomorphic to
each of its nondegenerate connected subsets. This gives a negative answer
to Erd\H{o}s's question of 1944, now numbered 910(i). The example has
small inductive dimension one and exactly continuum many nondegenerate
connected subsets. Every compact subset is totally disconnected,
and the non-cut points form a dense copy of the rationals. We characterize
exactly which sets of non-cut points can be removed while preserving
connectedness. The construction assigns heights on a metric tree
simultaneously for continuum many interval correspondences. A common
set of digit levels for each finite collection of correspondences rules
out reduced cycles on ordinary infinite addresses. A back-and-forth
construction then lifts every admissible subtree to a copy of the graph.
We also obtain a free action on a dense $G_\delta$ subset of the line. Separate
arguments give restrictions on indecomposable compactifications and
connected partitions. The counterexample
and its principal structural properties have been formalized in Lean~4.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 54D05, 54G20. Secondary 54F05, 54F45, 03E75.}\par
\smallskip
\noindent{\small\textit{Keywords.} Connected subsets, homeomorphism types, non-cut points,
dispersion sets, infinite addresses, dimension theory.}

\section{Introduction}\label{sec:intro}
A space is \emph{nondegenerate} if it contains at least two points.
In 1944 Erd\H{o}s asked whether every nondegenerate connected Euclidean
set contains a nondegenerate connected subset of a different
homeomorphism type \cite[p.~445]{E44}. He observed that even an arc
exhibits three types, represented by a closed interval, a half-open
interval and an open interval. We prove that the minimum number of
types is one.

\begin{theorem}\label{th:main}
There exists a nondegenerate connected set $X\subset\R^3$ with
$\ind X=1$ such that
\begin{equation*}\tag{H}\label{eq:H}
 Y\subseteq X,\qquad Y\ \text{connected},\qquad |Y|>1
 \quad\Longrightarrow\quad Y\cong X .
\end{equation*}
Both topologies are the usual subspace topologies. No regularity
assumption on $Y$ is needed.
\end{theorem}

In his 1982 account Erd\H{o}s attributed conditional counterexamples
to M.~E.~Rudin \cite[p.~77]{E82}. Rudin's published theorem
\cite[p.~15]{R58} gives, under the continuum hypothesis (CH), a
nondegenerate connected planar set $M$ such that $M\setminus A$ is
countable for every nondegenerate connected $A\subseteq M$. This
controls the size of the omitted set. To answer the homeomorphism
question one must also produce a homeomorphism for every such $A$.
In our example even the complement of a copy can have cardinality
$\ccont=2^{\aleph_0}$. The construction uses ordinary choice, including
a free ultrafilter on $\N$, and works in ZFC.

For a space $Y$ put $N(Y)=\{y\in Y:Y\setminus\{y\}\text{ is connected}\}$.
A \emph{dispersion set} here means a set whose removal leaves a totally
disconnected space. The following results describe the example more
precisely.

\newpage
\begin{theorem}\label{th:structure}
The set in Theorem~\ref{th:main} can be chosen with the following
properties, which also hold in every nondegenerate connected subspace.
\begin{enumerate}
\item Every compact subset is totally disconnected. Every continuous
map from a compact connected space into $X$ is constant.
\item There are exactly $\ccont$ nondegenerate connected subsets. Among
the proper ones there is a strictly increasing chain indexed by $(0,1)$.
\item $N(X)$ is dense and homeomorphic to $\Q$. It admits two partitions
\[
 N(X)=\bigsqcup_{j\in\N} B_j=\bigsqcup_{i\in\N} F_i .
\]
Each $B_j$ is closed in $X$ and is a dispersion set. Every nondegenerate
connected $A\subseteq X$ meets every $B_j$ in a copy of $\Q$.
Each $F_i$ is dense in $X$, and $F_i\cap B_j$ is dense in $B_j$ for
every $j$.
\item For every $D\subseteq N(X)$, the complement has at least two
points and
\begin{equation}\label{eq:delete}
 X\setminus D\ \text{is connected}
 \quad\Longleftrightarrow\quad
 B_j\subseteq\cl{B_j\setminus D}\quad\text{for all }j.
\end{equation}
In particular one may keep a single $F_i$ intact and remove any
selection of the remaining non-cut points. The result is a copy of $X$.
\end{enumerate}
\end{theorem}

The partitions in this theorem apply to the whole space at once.
When the theorem is applied inside $Y$, the set $N(Y)$ is computed in
$Y$. Cutting down a tree can create new endpoints.

\subsection{Organization and the order of the quantifiers}
Let $T$ be a tree made of countably many segments and $K$ a tree of
planes. We construct $H:T\to K$ and write
\[
 X_S=\{(t,H(t)):t\in S\}\qquad(S\subseteq T).
\]
The first projection is a continuous bijection from $X_T$ onto $T$.
Its inverse need not be continuous. A tree homeomorphism $f:T\to S$
lifts to a graph homeomorphism precisely when for all $x_m\to x$ in $T$,
\begin{equation}\label{eq:two}
 H(x_m)\longrightarrow H(x)
 \quad\Longleftrightarrow\quad
 H(f(x_m))\longrightarrow H(f(x)).
\end{equation}
This follows by testing convergence in each coordinate in both
directions. The distinction is essential. There are arcs in $T$, while
every path in $X_T$ is constant.

Sections~\ref{sec:tree}--\ref{sec:motion} specify the two spaces and
the homeomorphisms of $K$ used to change heights. In
Sections~\ref{sec:press}--\ref{sec:address} we choose \emph{one} function
which works for all permitted interval problems. Finite stops are handled
by compressing actual intervals, marks by pairing and correcting them,
and the other addresses by propagation along a forest. The forest also
gives an independent result on free actions of homeomorphisms of the
line (Theorem~\ref{th:free}).

In Section~\ref{sec:graph} we prove connectedness and extract two necessary
conditions on $S$ from connectedness of $X_S$. Only at this point do we
fix a particular $S$. Sections~\ref{sec:path}--\ref{sec:limit} construct
$f$ and prove \eqref{eq:two}. Section~\ref{sec:dim} embeds the graph
in three-space, and Sections~\ref{sec:structure}--\ref{sec:category}
establish the remaining properties. Section~\ref{sec:compact} explains
a limitation of the approach through indecomposable continua.
Section~\ref{sec:part} gives conditional restrictions on arbitrary
examples. Section~\ref{sec:formal} specifies the scope of the formal verification.

Throughout, $\N=\{0,1,\ldots\}$ and $\rho_i=2^{-i}$. Closures, density
and connectedness are relative to the indicated spaces. We write
$\ind$ for small inductive dimension. The other question in
\cite[p.~77]{E82}, concerning the number of connected subsets in
intrinsic dimension greater than one, is outside the scope of
Theorem~\ref{th:main}.

\section{A tree of segments and a tree of planes}\label{sec:tree}
\subsection{The order completion of the address space}
Order $\A=\Q^\N$ lexicographically, beginning at digit zero. Write
$P_0$ for its eventually zero sequences. Between two different
addresses we can insert a member of $P_0$ by using an intermediate
rational at the first difference and then zeros. Thus $P_0$ is a
countable dense linear order without endpoints. Fix an order
isomorphism $\eta:\Q\to P_0$, and put
\[
 v(x)=\sup\{q\in\Q:\eta(q)<x\}.
\]
The initial segment is nonempty and bounded above. Inserting a third
address proves $q<v(x)$ if and only if $\eta(q)<x$. Consequently $v$
is strictly increasing, $v(\eta(q))=q$, and $v^{-1}(\Q)=P_0$.

For a nonempty finite word $p$ let $I_p$ be the open interval between
the infimum and supremum of the images of its extensions. Put
$L_n=\bigcup_{|p|=n}I_p$ for $n\ge1$, and $L_0=\R$. Write
$x|n$ for the first $n$ digits, and $p^\frown q$ for a word with an
appended digit. These intervals are called \emph{cells}.
\begin{lemma}\label{lem:address}
An address image $v(x)$ lies in $I_p$ exactly when $x$ extends $p$.
Closures of distinct cells of the same depth are strictly separated.
Each child closure lies inside its parent. The $L_n$ are dense open
sets and
\[
 v(\A)=\bigcap_{n\ge1}L_n,\qquad
 W=v(\A\setminus P_0)=\Big(\bigcap_{n\ge1}L_n\Big)\setminus\Q ,
\]
and the closed cells along any address shrink to its image.
\end{lemma}
\begin{proof}
Varying the first unused digit in both directions puts each extension
strictly between the bounds. Two intermediate digits at the first
difference of distinct prefixes give a positive gap between their
closures. The same argument using smaller and larger siblings bounds
a child closure inside its parent. All rational points lie in every
$L_n$. Membership in all layers gives compatible prefixes by nesting
and separation. If the resulting address had a different image, a
rational strictly between the two points would have every one of the
same prefixes. This is impossible. The same rational separation on
either side of an address proves the shrinking assertion.
\end{proof}

There are three kinds of real positions. We call $W$ the
\emph{ordinary addresses}, $\Q$ the \emph{marks}, and
$\R\setminus v(\A)$ the \emph{finite stops}. Cell endpoints are finite
stops. Each nonempty interval contains the closure of a cell and,
in fact, such closures at every sufficiently large depth. Thus finite
stops are dense and $W$ is a dense $G_\delta$.

\subsection{Gluing blocks}
For either tree take a block $D$ with origin $0$, a countable set
of distinct nonzero attachment points $b_a$ in it, and a positive
weight $s_p$ on each finite word $p$ in the attachment labels. From here on we use $ap$ for
a child of $p$ in a \emph{block} tree, so the newest label comes first.
A point has coordinates $x_p\in D$ with
\begin{equation}\label{eq:blocks}
 |\{p:x_p\ne0\}|<\infty,\qquad
 x_{ap}\ne0\ \Longrightarrow\ x_p=b_a,\qquad
 d(x,y)=\sum_p s_p\|x_p-y_p\|.
\end{equation}
The nonzero coordinates lie on one finite chain. A point in block
$p$ has its specified coordinate there, the forced attachment
coordinates at its ancestors and zeros elsewhere. The origin in a
child is exactly the attachment point in the parent. The last active
block gives a canonical representation, with the root used for the
all-zero point. Each block is closed and isometric to the scaled copy
of $D$, so the whole space is separable when $D$ is separable.

For $T$ take $D=[0,1]$. Attach a child at a rational $t\in(0,1)$
if the last nonzero digit of $\eta(t)$ is $1$. Both attachment marks
and other marks are dense in every open subinterval, since any prefix
can be continued to end in $1$ or $2$ and then zeros. Fix an injection
$\nu$ from the block indices into $\N$, take $s_p=\rho_{\nu(p)}$,
and write $p(t)$ for the point of segment $p$ at coordinate $t$.
Use a fixed injection into $\N$ of pairs consisting of a segment
number and a rational position. The identifier $i$ of a marked point
is always read in its parent segment if it is an attachment.
In particular each identifier names at most one point in the whole
tree.

\begin{lemma}\label{lem:tree}
The segment $[x,y]_T$ consists of the legal points whose coordinates
lie between the respective coordinates of $x$ and $y$. It is a metric
arc if $x\ne y$. Projection onto it is given by taking coordinatewise
medians with $x,y$, and is $1$-Lipschitz. The directions
\[
 D_a(b)=\{t:a\notin[b,t]_T\},\qquad b\ne a,
\]
are the components of $T\setminus\{a\}$, are open, and form a subbase
for the topology. There are at most three directions at a point.
The points with one direction, called \emph{original tips}, are the
left root endpoint and the right endpoints of the segments.
\end{lemma}
\begin{proof}
Every finite collection of points lies in a finite subtree obtained
by adjoining the finitely many segments in their ancestor chains.
In this subtree the unique route varies each relevant coordinate
monotonically, so its length equals \eqref{eq:blocks}. Equality in
the triangle inequality through a third point is precisely
betweenness in each coordinate. The common point of the three pairwise
routes gives the median formula, hence also the Lipschitz bound. The
same finite-tree argument identifies the directions and their
number. Each direction contains around $t$ the open ball of radius
$d(t,a)$. The other directions are also open, and each direction is
path connected.

To refine a ball about $x$, first discard a tail of segment weights
of total sum smaller than half its radius. For each remaining
coordinate $p$, impose sufficiently close upper and lower bounds on
$t_p$ around $x_p$. A strict upper bound $t_p<c$ with $x_p<c<1$
is enforced by staying in the direction of $x$ at $p(c)$, and
similarly for lower bounds. These finitely many restrictions suffice
by \eqref{eq:blocks}.
\end{proof}

A set $S\subseteq T$ is \emph{convex} if it contains all segments
between its points. Every connected subset is convex, by the direction
separations. Directions cut out a subbase also on a convex subtree,
using cuts in the subtree, since a cut outside it cannot separate
its points. It follows that a betweenness-preserving bijection in both
directions between convex subtrees is a homeomorphism.

\subsection{Height space and endpoint data}
For $K$ take $D=\R^2$ with the maximum norm, all $s_p=1$, and a
countable dense set $J_0\subset D\setminus\{0\}$ of attachments
specified in Section~\ref{sec:motion}. Write $[p,z]$ for the point with
local coordinate $z$ in plane $p$, $o$ for the root origin, $V=K\setminus
\{o\}$ and $J=\{[p,a]:a\in J_0\}$ for the countable set of joints.
It is dense in $K$. Removing a joint separates the child side from
the rest. Indeed the side where the corresponding child coordinate
is nonzero is open, and every route from that side to the other side
passes through the joint, with the two distances adding there.
Both sides meet the interiors of plane patches.

Enumerate $J$ as $(e_n)_{n\in\N}$. Prescribe $H=e_n$ at the right
endpoint of a child whose attachment address ends in $n,1,0,0,\ldots$,
where $n$ is read as a rational. The last nonzero digit specifies the
place of the $1$, so there is no ambiguity. Give all remaining original
tips height $e_0$. The tips of each prescribed height are dense in
$T$. Indeed any nonempty open set contains an open piece of an original
segment. Attachment marks of the required form are dense in this
piece, and only finitely many child lengths exceed any given positive
bound. All other heights will lie in $V\setminus J$.

\fig{blocks}{Left, a finite part of the parameter tree. At a marked
attachment the incoming child starts at the very same point of the
parent segment. Right, two consecutive height planes share one joint.
The planes have equal metric weights. The drawings indicate incidence
only.}{fig:blocks}

\section{Homeomorphisms of the height space}\label{sec:motion}
We need two operations. A mark must sometimes change its prescribed
height while the heights of many other marks stay fixed. Also, a tip
may have to be matched to a new endpoint whose height is not a joint.
We choose all the elementary plane maps before selecting the invariant
attachment set.

\subsection{Plane maps and the attachment set}
Write $P=(\R^2,\|\cdot\|_\infty)$. For $r>0$ and $\|d\|\le1/2$ put
\[
 L_{c,r,d}(z)=z+(r-\|z-c\|)_+d,\qquad a_+=\max(a,0).
\]
This is the identity outside $B(c,r)$. The added term is
$1/2$-Lipschitz, so the map and its inverse have Lipschitz constant
at most $2$. Surjectivity follows by solving for $z$ by contraction
with the image fixed. Choose a countable family of these maps with
centres in a fixed countable dense subset of $P$, radii $\rho_n$,
and directions in a countable dense subset of the open half-unit ball.

Reserve in the root plane two places for every mark identifier $i$,
\[
 u_i=(\rho_{2i}/8,0),\qquad v_i=(\rho_{2i+1}/8,0).
\]
We use the same symbols for the corresponding points of $K$.
The only accumulation point of the places is $0$. For $i\ne j$ and
$a\in\{u_i,v_i\}$ choose a homeomorphism $\tau_{ij,a}$ of $P$ inducing
\begin{equation}\label{eq:turn}
 a\longmapsto u_j\longmapsto v_j\longmapsto a
\end{equation}
and fixing the other places and $0$. It can be supported inside
$B(0,\rho_{\min(i,j)}/4)$. To see this, join two points to be moved
by a polygonal path avoiding the other prescribed points and $0$.
An intermediate vertex outside countably many forbidden lines suffices.
The compact path has positive distance from the closed forbidden set
and from the complement of the ball. Moving a point along sufficiently
short successive pieces is achieved by the maps $L_{c,r,d}$ with
unrestricted parameters. Use a temporary point to exchange two
places, then compose two exchanges. For $i=j$ take the identity.

Let $G_0$ be the countable group generated by the chosen turns and the
countable family of plane maps. Remove the $G_0$-orbits of $0$ and of
all places. The remainder is dense. Saturating a countable dense
subset of this remainder under $G_0$ gives the required $J_0$. In
particular, every chosen plane map permutes $J_0$.

\subsection{Lifting a map of one plane}
Suppose $L$ permutes $J_0$ and fixes $0$. Its extension $L^p$ acts on
plane $p$ by $L$ and carries the whole descendant branch at $a$ to the
one at $L(a)$, preserving internal coordinates. All other points are
fixed. Relabelling descendants is a permutation of the corresponding
blocks. Since their weights are equal,
\begin{equation}\label{eq:distance}
 d_K(L^p x,L^p y)=d_K(x,y)-\|x_p-y_p\|+\|Lx_p-Ly_p\|.
\end{equation}
This proves continuity and, using $L^{-1}$, continuity of the inverse.
If $L$ fixes $x_p$ then $L^p$ fixes $x$. We will also use
\begin{equation}\label{eq:foot}
 d_K(x,[p,a])=d_K(x,[p,x_p])+\|x_p-a\| ,
\end{equation}
in which the first term is unchanged if $x$ is replaced by $L^p x$
and its foot by $[p,Lx_p]$.

Fix $b_*\in J_0$ of norm greater than $1$. In its child plane choose
points $\alpha_n$ with nonzero local coordinates converging to $0$
and outside $J_0$. Use only the countable small moves which fix $0$
and $b_*$ and fix the tail of this sequence of local coordinates.
The allowed motions are finite compositions of these moves lifted
in arbitrary planes and of the turns lifted in the root. Denote the
resulting countable monoid by $\Gamma$ and the group obtained on
adjoining inverses by $\widehat\Gamma$. Both preserve $V$ and $J$.
Each element fixes all sufficiently late $\alpha_n$. Every point in
\[
 \mathcal P=\{x\in K:x_{\varnothing}=b_*\}
\]
and indeed a common open neighbourhood of this set is fixed by every
turn. The set $\mathcal P$ is invariant under $\widehat\Gamma$.
We use the countable orbit $\Orb=\widehat\Gamma\alpha_0\subset
\mathcal P\setminus J$ for the ordinary addresses. More generally,
for every $z\in V$ all turns with both indices sufficiently high
fix a common neighbourhood of $z$, because $z_{\varnothing}\ne0$.

\begin{lemma}[Terminal approximation]\label{lem:landing}
There is a function $N:V\to\N$ with the following properties.
\begin{enumerate}
\item If $i,j\ge N(z)$, every turn $\tau$ as in \eqref{eq:turn}
satisfies, for all $v\in K$,
\[
 |d_K(\tau v,z)-d_K(v,z)|\le\rho_i+\rho_j .
\]
\item Given $g\in\Gamma$, $k\in\N$ and $z'\in V\setminus J$, one
can choose $w\in J$ and $g_0=g,g_1,g_2,\ldots\in\Gamma$ fixing a
common tail of the $\alpha_n$, with
\begin{equation}\label{eq:landing}
 t_j\to w\quad\Longleftrightarrow\quad g_j(t_j)\to z'
 \qquad(t_j\in K).
\end{equation}
There is at most one index $i$ for which some postcomposition
$g_jg^{-1}$ moves either of $u_i,v_i$. For $k\ge N(z)$,
\begin{align}
 |d_K(g_j v,z)-d_K(gv,z)|&\le\rho_k \quad(v\in K),\nonumber\\
 |d_K(z',z)-d_K(gw,z)|&\le\rho_k .\label{eq:landcost}
\end{align}
\end{enumerate}
\end{lemma}
\begin{proof}
Enumerate $J_0$. Choose $N(z)$ so that the turn ball of that index
misses $z_\varnothing$ and the first $N(z)$ entries include all
attachment coordinates of $z$. For (i), \eqref{eq:distance} applies
with $z$ fixed, and the displacement in the plane is bounded by the
diameter of the turn ball.

Write $z'=[p,a]$ in its last active plane. Thus $a\notin J_0\cup\{0\}$.
Take an open ball about $a$ of diameter less than $\rho_k$ whose
closure avoids $0,b_*$ and the first $k$ attachments. Make it so small
that it meets at most one pair of places. Inside it choose an allowed
centre $c$ and a dyadic radius $r$ with $a\in B(c,r/8)$ and
$\cl{B(c,r)}$ still inside the chosen ball. Choose $q\in J_0$
sufficiently close to $a$ that
$\|(a-q)/(r-\|q-c\|)\|<1/2$. Approximate this vector by the allowed
directions. The resulting maps $L_j$ send $q$ to points converging
to $a$, with a common bound of $2$ on both Lipschitz constants. Their
supports avoid a common neighbourhood of $0$.

Take $w=g^{-1}[p,q]$ and $g_{j+1}=L_j^p g$. By
\eqref{eq:distance} the lifted maps have the same uniform bounds, and
$g_{j+1}w\to z'$. This proves both implications in
\eqref{eq:landing}, also along any subsequence of indices tending to
infinity. Only a root move can affect a place. If $p$ is the last
active plane of $z$, use \eqref{eq:foot} to bound the change in distance
by the local displacement. Otherwise $z_p$ is either zero or a protected
attachment. Now use \eqref{eq:distance}. Taking limits at $v=w$
gives the second inequality of \eqref{eq:landcost}.
\end{proof}

The orbit $\Orb$ contains at least two points. Otherwise apply
\eqref{eq:landing} with $g=\id$, $z'=\alpha_0$ and $t_j=\alpha_0$.
Its reverse implication gives $\alpha_0=w\in J$, a contradiction.

\subsection{Two roles for a mark}
The prescribed height of mark $i$ is $u_i$. For sets of identifiers
$I$ on the source side and $I'$ on the target side say that $g$ is
\emph{admissible} if
\begin{equation}\label{eq:ready}
 g(u_i)\in\{u_i,v_i\}\quad(i\in I),\qquad
 g(u_i)=u_i\quad(i\in I\cap I').
\end{equation}
For a pairing $i\mapsto j$ replace $g$ by
$\tau_{ij,g(u_i)}g$, using the root lift. It sends $u_i$ to $u_j$.
On removing $i$ from $I$ and $j$ from $I'$ it is still admissible.
Indeed the only remaining source that can be affected is $j$. If
present, its old image was $u_j$ and its new image is $v_j$.
This is the reason for the second place. The argument iterates along
any finite record of pairs having no repetition in either role. We
use the order of the corrections in such a record, and write $g_\ell$
for the resulting motion, with $g_\emptyset=g$.

\section{Closed sets, patterns and compression}\label{sec:press}
\subsection{A closed-set test}
Choose a countable dense subset $D_0$ of $\R$ omitting $0$ and both
coordinates of every member of $J_0$. Let $G$ be the union, in every
plane of $K$, of the horizontal and vertical lines at levels in $D_0$.
Then $G$ is dense in $K$, lies in $V\setminus J$, and any two of its
points in one plane can be joined by a compact polygonal path in that
plane's grid. Write $\mathcal C=\{0,1\}^{\N}$ with the product topology.

\begin{lemma}\label{lem:seed}
There exists $h_*:\mathcal C\to G$ such that every closed
$F\subseteq\mathcal C\times K$ meeting $\{c\}\times G$ for each
$c\in\mathcal C$ meets the graph of $h_*$.
\end{lemma}
\begin{proof}
The product has a countable base. Code a closed set by the basic
open sets missing it. At the distinct code $c_F$ of each qualifying
set choose $h_*(c_F)$ in its section at $c_F$, with value in $G$.
Fill all unused codes with a fixed member of $G$.
\end{proof}

This use of closed sets is related to the connected graph method of
Jones \cite{Jones}. We shall need a copy of this same function on finite
stops in every interval. Its values may be highly discontinuous.

\subsection{Compressing closed fibres}
Suppose that in an open interval $U$ we have closed nondegenerate
intervals $[a_q,b_q]$, $q\in\Q$, with $b_q<a_r$ for $q<r$, and with
dense union of interiors. Define
\begin{equation}\label{eq:cut}
 \kappa_U(t)=\sup\{q\in\Q:b_q<t\}\qquad(t\in U).
\end{equation}
The intervals on each side of $t$ bound the cut, and
\begin{equation}\label{eq:compare}
 q<\kappa_U(t)\ \Longleftrightarrow\ b_q<t,\qquad
 \kappa_U(t)<q\ \Longleftrightarrow\ t<a_q.
\end{equation}
For example, if $b_q<t$, an interior point of some interval lies
strictly between $b_q$ and $t$. Its index exceeds $q$, and any
intermediate index has right endpoint below $t$. The other strict
comparison is symmetric. Conversely the asserted endpoint inequalities
follow by comparing with an intermediate rational. Thus $\kappa_U$
is continuous, nondecreasing, onto $\R$, and its fibre at $q$ is the
whole closed interval. An irrational fibre is a singleton, since a
nontrivial interval of constancy would contain a child interior.
The inverse on irrational values is continuous, as one sees by
bracketing the unique preimage with two nearby points.

For $|p|=n\ge1$, compress the children in $I_p$ by the next digit,
writing the map as $\pi_p$. Thus $\pi_p(v(x))=x_n$ for $x|n=p$.
Call $U$ \emph{saturated at depth $n$} if every $n$-cell meeting $U$
is contained in $U$. In such a $U$, order all its depth $n+1$ cells
together. Their order is countable, dense and without endpoints.
Indeed their interiors are dense, distinct closures have a gap, and
each closure is internal to its parent. Reindex them increasingly by
$\Q$ and apply \eqref{eq:cut}. This is the total compression at depth
$n$. It allows a single correspondence to span several parents and
their intervening cuts. In the single-parent case we may and do use
the original next digit.

\fig{compression}{A total compression across two displayed parents.
The graph is schematic. A rational level includes both ends of its
closed child. At an irrational level there is one preimage. The
unshaded portions stand for further cells and finite stops.}{fig:press}

\subsection{Patterns on the compressed line}
A \emph{pattern} consists of a compact $C\subseteq\R\setminus\Q$ and
an arbitrary map $C\to V\setminus J$. A copy on another compactum
is transported by a strictly monotone homeomorphism of the supports.
We specify the direction when necessary. Every such $C$ is nowhere
dense and has only countably many clopen subsets, by compactness and
a countable base.

Given a countable collection of patterns, close it under clopen
restriction and application of elements of $\widehat\Gamma$ to the
values. This still gives a countable collection $\mathcal L$. A line
of colours is \emph{rich for $\mathcal L$ with background $\alpha$}
if it consists of a specified countable disjoint collection of compact
copies of members of $\mathcal L$, takes the value $\alpha$ elsewhere,
and contains designated copies of each pattern in both directions in
every open interval. Such a line always exists. Enumerate pattern,
direction and rational open interval requirements. At each step
avoid the finitely many earlier compacta and place the requested copy
in a remaining gap by an affine map with rational translation and
nonzero rational slope of the required sign. It still misses $\Q$.
In particular every rational receives the background colour.

Realize $h_*$ on a compact subset of $\R\setminus\Q$ by sending the
binary digits to $1,2$ and applying $v$. This is a continuous embedding
by Lemma~\ref{lem:address}. Call the resulting pattern the seed.
Start with $F_1\equiv\alpha_0$. At step $n\ge1$, take the seed and
the restrictions of $F_n$ to all compacta of the form
\begin{equation}\label{eq:scrap}
 \big((\R\setminus L_n)\cap [a,b]\big)
       \setminus\bigcup_{r=1}^{k}(a_r,b_r)
\end{equation}
with rational endpoints. These sets avoid the rationals. Close this
collection as above to obtain $\mathcal L_n$, take a rich line $c_n$
with background $\alpha_n$, and set
\[
 F_{n+1}(t)=
 \begin{cases}
 c_n(\pi_p(t)),&t\in I_p,\ |p|=n,\\
 F_n(t),&t\notin L_n .
 \end{cases}
\]
For each finite stop $t$, let $F(t)$ be its eventual value. Once
$t\notin L_n$ it never changes. In particular in
$I_p\setminus L_{n+1}$ the final value is $c_n(\pi_p(t))$, including
the two endpoints of every child, both of which receive $\alpha_n$.

\begin{lemma}[Local copies]\label{lem:copies}
Every nonempty real open interval contains the image of a continuous
injection $j:\mathcal C\to\R$ consisting of finite stops, with
$F(j(c))=h_*(c)$ for all $c$. Also, for every sufficiently large $n$
the interval contains a finite stop of height $\alpha_n$.
\end{lemma}
\begin{proof}
Take a cell with closure in the interval, pull a seed copy back by
the inverse of $\pi_p$ on irrational values, and use the preceding
formula. For the second assertion take an endpoint of a child of
any sufficiently deep cell in the interval.
\end{proof}

\begin{lemma}[Compatibility of total compression]\label{lem:mixed}
Let $U$ be saturated at depth $n\ge1$. On its total compression line
put $m_U(q)=\alpha_n$ at rationals and
$m_U(z)=F(\kappa_U^{-1}(z))$ elsewhere, using the unique preimage.
Then $m_U$ is rich for $\mathcal L_n$ with background $\alpha_n$, and
\[
 F(t)=m_U(\kappa_U(t))\qquad(t\in U\setminus L_{n+1}).
\]
\end{lemma}
\begin{proof}
The only rational fibres relevant to the displayed equality are
child endpoints. Their parent compressions take rational values, so
the equality holds there as well.

For the older part $U\setminus L_n$, enumerate rational closed
intervals inside $U$ and remove from each the interiors of the
preceding ones. Intersect with $\R\setminus L_n$. This partitions the
older part into compacta of the form \eqref{eq:scrap}, since no
rational boundary point belongs to that part. Total compression is
injective there and takes only irrational values, as all the new closed
children lie inside their parents.

For each parent $I_p\subset U$, transport the designated compact
copies on the $c_n$ line by $z\mapsto\kappa_U(\pi_p^{-1}(z))$.
On their irrational supports this map is continuous and strictly
increasing, with irrational values. The images are disjoint from
one another and from the old part. All other positions read
$\alpha_n$. Finally, any open interval on the total line contains a
rational label of a child. In the same parent one can find a second
label inside that interval. Indeed one may first choose two rational
labels on either side, then use the density of the order inside the
parent between its chosen child and the appropriate neighbour or end
of that parent. The parent labels are a convex subset of the rational
order with no endpoints. Between two such labels an open interval
of the parent compression is available. Richness of $c_n$ supplies
the desired copies there.
\end{proof}

\section{A countable family of coordinated line maps}\label{sec:line}

The next lemma solves two problems at once. We can match the colours
on the irrational positions and prescribe the order on the rational
positions. We can also make the rational permutations for distinct
requests sufficiently independent.

\begin{lemma}[Line matching]\label{lem:line}
Suppose two lines $c,c'$ are rich for the same collection, closed under
clopen restriction and the value transformations in $\widehat\Gamma$.
Let their background values be $\alpha,\alpha'$ and let
$g\in\widehat\Gamma$ satisfy $g\alpha=\alpha'$. In either prescribed
orientation there is a homeomorphism $P$ of $\R$ carrying $\Q$ onto
$\Q$ with
\begin{equation}\label{eq:line}
                    c'(P(t))=g(c(t))\quad(t\in\R).
\end{equation}
One rational pair can be imposed in advance.
\end{lemma}

\begin{proof}
Keep a compact partial matching, initially empty or consisting of
the given pair. Both projections are injective and the matching has
the specified orientation. It matches rational points to rational
points and parts of the specified copies to parts of specified copies.
In each copy the unused remainder is relatively clopen. We can work
in increasing order by reflecting the target coordinate if needed.

An unpaired rational belongs to an open gap of the compact first
projection. The corresponding gap in the second projection is open
and nonempty, since a largest paired point on the left and a smallest
one on the right, whenever both exist, have strictly ordered images.
Any rational in it can be used, with the option of avoiding a finite
forbidden set. This does not affect the compact patterns.

For a designated source copy the unused part is compact. The open
gaps of the complement of the first projection give a disjoint open
cover of that part, so only finitely many meet it. The pieces are
relatively clopen in the copy. For each piece, transfer its colours
by $g$ and choose a designated copy with the required orientation in
the corresponding target gap. The entire target copy there is unused.
The resulting matching is still compact, and the unused parts still
have the required property. The reverse task uses $g^{-1}$.
These operations only specify the new pairs. No intervening intervals
are filled in at a finite stage.

Enumerate the rational and the designated-copy tasks in both directions.
The rational bijection in the limit extends uniquely by order completion
to a real homeomorphism. All matched pairs lie on its graph, since
the intervening rational cuts determine their images. The remaining
points on the two sides have the respective background colours, proving
\eqref{eq:line}.
\end{proof}

A labelled rational edge for a map $P_\lambda$ joins $q$ to
$P_\lambda(q)$ with its given direction. Edges can be traversed either
way. A walk is \emph{reduced} if it has no adjacent traversal and
reverse traversal of the same edge. In a cyclically reduced closed walk
the same condition applies across the join.

\begin{lemma}[Simultaneous rational permutations]\label{lem:forest}
For countably many labelled applications of Lemma~\ref{lem:line},
each either free of prescribed pairs or required to fix zero, the maps
can be chosen so that every nonempty cyclically reduced closed walk
of rational edges consists of prescribed loops at zero.
\end{lemma}
\begin{proof}
Initialize all the required loops. Interleave the countable task
lists, using one task at a time. When a new rational pair is required,
choose its unprescribed end to be nonzero, different from its prescribed
end and unused in either role for \emph{every} label. Only finitely
many nonzero rationals have been used so far, since all compact copies
avoid $\Q$. A compact partial matching is maintained separately for
each label.

Give zero rank $0$. Give the fresh end chosen at stage $k$ rank $k+2$.
All other nonzero rationals get rank $1$. An end already used can
never be a future fresh end. Thus every edge other than a prescribed
loop has a unique higher end. At any positive-rank vertex at most one
edge, including its label and direction, joins it to a lower vertex.
A maximum-rank occurrence of positive rank in a cyclically reduced
closed walk would force an immediate reversal. This proves the claim.
\end{proof}

For every $n\ge1$ apply Lemma~\ref{lem:forest} on the single line
$c_n$ to all names
\begin{equation}\label{eq:name}
 (\sigma,\varepsilon,g,\ell),\qquad
 \sigma\in\{0,1\}^n,\quad\varepsilon\in\{+,-\},\quad
 g\in\Gamma,\quad g\alpha_n=\alpha_n,\quad \ell\in\{0,1\}.
\end{equation}
The orientation is $\varepsilon$. The bit $\ell=1$ prescribes
$0\mapsto0$ and is called a lock. The resulting maps will be the
\emph{standard} choices at level $n$. During the construction we also
use exceptional maps prescribed on one arbitrary rational pair by
Lemma~\ref{lem:line}. They are never counted as standard choices.
The sign in \eqref{eq:name} concerns order on the line and is
independent of the direction of traversal of an edge.

\section{Simultaneous assignment on infinite addresses}\label{sec:address}
\subsection{Interval requests}
We work on an entire copy of the real line for each segment number $s$.
Extend the identifiers to an injection $(s,q)\mapsto i(s,q)$ on
$\N\times\Q$, choosing it on that whole set from the outset. Only
the coordinates in $(0,1)$ will be used on the tree.

A request consists of a depth $n\ge1$, two nonempty bounded open
intervals $U,U'$ saturated at depth $n$, two segment numbers $s,s'$,
a sign $\varepsilon$, and colourings of the rational marks in each
interval with two colours, both dense. It includes an initial motion
$g$ satisfying \eqref{eq:ready} on the two sets of mark identifiers,
and $g\alpha_m=\alpha_m$ for $m\ge n$. All these data are chosen
independently of the heights yet to be assigned on $W$.

\begin{theorem}[Simultaneous assignment]\label{th:sim}
There are functions $h_s:\R\to V\setminus J$, for $s\in\N$, with
\begin{equation}\label{eq:heights}
 h_s(t)=
 \begin{cases}
 F(t),& t\text{ a finite stop},\\
 u_{i(s,t)},&t\in\Q,\\
 \text{a member of }\Orb,&t\in W ,
 \end{cases}
\end{equation}
such that for every request there is an interval homeomorphism
$\phi:U\to U'$ of the requested sign, matching the marks bijectively
and preserving their colours. It preserves the three kinds of positions.
At each $t\in U$ there is a finite record $\ell(t)$ of matched mark
pairs, in the order in which their corrections are to be applied, with
\begin{equation}\label{eq:master}
                 h_{s'}(\phi(t))=g_{\ell(t)}(h_s(t)).
\end{equation}
No source or target identifier occurs twice in a record in that role.
A mark's record ends in its own pair. At ordinary addresses the record
is empty. The records also satisfy Lemma~\ref{lem:germ} below.
\end{theorem}

\subsection{The first pairing and the digit tables}
Apply Lemma~\ref{lem:line} to the two total compressions at depth
$n$, using Lemma~\ref{lem:mixed} and $g$. Its rational bijection
pairs the depth $n+1$ cells. Inside each such pair, delete the two
prefixes of length $n+1$. Retain the original digit numbers for the
tails. There are at most $\ccont$ pairs when all requests are included,
since a colouring has a countable domain. Give each \emph{request
together with its source initial cell} a distinct infinite binary
code $\beta$. The use of the cell as part of the name will be important
when reading an edge backwards.

In two matched cells of depth $m$, the next digit is to be
transformed by a rational permutation underlying a line
homeomorphism $P$. Its choice depends only on the source prefix
already read. It pairs the children, changing digit $x_m$ to $P(x_m)$.
Every row has sign $\varepsilon$. The current motion $g_\ell$ in a
cell is obtained from the initial motion by the corrections inherited
along its ancestors. It fixes $\alpha_m$ since all turns fix the
protected set. A standard row uses \eqref{eq:name} with
$\sigma=\beta|m$ and transformation $g_\ell$.

We keep commitments between marks. At each finite depth a cell contains
at most one committed mark in the current construction, and that mark
and its mate have tails identically zero from this depth onwards.
Such a cell uses a locked standard row. Only its zero child inherits
the commitment. All children inherit the correction record. Other
cells normally use an unlocked standard row.

\begin{lemma}[A finite extension]\label{lem:insert}
Starting at any current depth, a specified uncommitted mark on
either side can be paired with a mark of the same colour in finitely
many further levels. All earlier commitments persist. Every row
containing a previously committed zero tail remains standard and locked.
\end{lemma}
\begin{proof}
Advance by standard rows until the given address lies in a cell free
of a commitment. This takes finitely many steps, because a different
address eventually leaves a given zero tail. Pick a mark of the same
colour in the paired cell, using density. Along these two addresses
use Lemma~\ref{lem:line} with one prescribed digit pair per level.
Take at least one step and go far enough for both remaining tails
to be zero. All other rows use standard choices. If the specified
mark was on the target side, read the inverse permutations to find
the source cell and prescribe the pairs in source-to-target order.

In the final cell append the matched pair $i\mapsto j$ to its record,
apply \eqref{eq:turn} with the then current image of $u_i$, and lock
the two zero tails. By \eqref{eq:ready} and the two-role argument, the
update is legal, including when $i=j$. Indeed the inherited record
only used committed marks, and neither identifier has appeared in
its present role. The new correction changes no previously decided
cell boundary, whose height is protected. No other commitment lies
in the cell to which the correction is applied.
\end{proof}

\subsection{Common standard levels}
Fix a free ultrafilter $\OO$ on $\N$. It will be used for every code.
For one code enumerate all source and target marks in its paired cells
in a single list. Starting at $d_0=n+1$, construct depths
$d_0<d_1<\cdots$ in advance for a binary tree of decisions. At depth
$d_k$ there are at most $2^k$ histories. For each history prepare two
extensions. An idle extension uses standard rows only. A working
extension satisfies the first unfulfilled task by Lemma~\ref{lem:insert}.
Choose one such extension per history, take a common strictly larger
depth $d_{k+1}$ at least as large as all their finishing depths, and
pad by standard rows. Keep both choices for the next step.

The blocks $[d_k,d_{k+1})$ of digit indices partition a cofinite tail.
Exactly one of the unions of even and odd blocks belongs to $\OO$.
Make that parity idle and the other parity working. Infinitely many
working rounds exhaust the list. The union $U_\beta$ of the idle blocks
belongs to $\OO$, and every row at each of its levels is standard.
All locked rows are standard even during working blocks.

\fig{levels}{Two possible block schedules on the same absolute digit
axis. Filled blocks are idle. The highlighted column is a common
standard level. The ultrafilter gives arbitrarily late such levels
for every finite set of codes.}{fig:levels}

The completed tables give bijections of full addresses within each
initial pair. Decoding the target recursively determines each next
source digit, since the previously decoded prefix determines its
permutation. This also proves that the first place of disagreement
of two tails is preserved. All marks on both sides have been paired.
Consequently the bijections restrict to ordinary addresses. Their
union for a request has the prescribed order and extends uniquely
to a homeomorphism $\phi:U\to U'$ by density. It extends to the closed
intervals with the corresponding order of the ends.

\begin{lemma}[Recovery of actual coordinates]\label{lem:through}
The interval map carries each paired cell onto its mate. In a paired
parent $I_p\to I_{p'}$ of depth $m\ge n+1$ with row $P$ it satisfies
\[
             \pi_{p'}(\phi(t))=P(\pi_p(t))\qquad(t\in I_p).
\]
The same identity holds for the two total compressions with their
initial line map. In particular membership in $L_m$ is preserved for
$m\ge n+1$.
\end{lemma}
\begin{proof}
The images of addresses in each cell are coinitial and cofinal in
its mate, with order reversed when appropriate. Apply the same
observation to the inverse. This proves the cell assertion even at
positions without addresses. Each displayed coordinate identity
holds on the dense address images by the digit rule. Both sides
are continuous, so the identities hold everywhere in their domains.
\end{proof}

\subsection{Why propagation has no ambiguity}
Form a graph on $\N\times W$. A code gives an edge from $(s,t)$ to
$(s',\phi(t))$ wherever that code's initial cell contains $t$.
It carries the initial transformation $g$ of the request. Multiple
labels are retained. The reverse direction carries $g^{-1}$.
\begin{lemma}\label{lem:nocycle}
This graph has no nonempty reduced closed walk.
\end{lemma}
\begin{proof}
A shortest such walk is cyclically reduced. Choose $m$ above every
initial prefix length on it, so large that the length-$m$ prefixes
of the finitely many distinct codes distinguish them, and with
$m\in\bigcap_\beta U_\beta$ for the codes on the walk. This is
possible since the intersection belongs to a free ultrafilter.

Read just digit $m$ at each vertex. Each step now uses a standard
rational edge, in the direction of traversal. For a backwards step
one reads the row at the original source prefix. An adjacent inverse
pair of labelled edges would have the same code in opposite directions.
The partial bijection belonging to that code has unique forward and
backward values at the common vertex. Thus the original steps would
already have cancelled. The projected walk is cyclically reduced.

Lemma~\ref{lem:forest} forces all digits on this walk to be zero and
all rows to be locked. In particular every step follows a locked
zero child. The next row is therefore standard and locked, whether
or not $m+1$ is an idle level. The longer prefixes still distinguish
the codes. Repeating the argument gives zeros at \emph{every} later
level. Each vertex would be a mark, contrary to membership in $W$.
\end{proof}

Choose a representative in each component, give it value $\alpha_0$,
and carry this value along a finite walk using the transformations
on the edges. Traversing one walk and returning along another gives
a closed walk. Removing inverse pairs leaves the empty walk by
Lemma~\ref{lem:nocycle}. Thus the value is well defined, lies in
$\Orb$, and is transported by the initial transformation along
every edge.

\subsection{Reading the three kinds of positions}
Use the propagated values on $W$ and the other two prescriptions
in \eqref{eq:heights}. For $t\notin L_{n+1}$ use the empty record and
Lemma~\ref{lem:mixed} on both sides. For a later stop let $I_p$ be
the last open cell containing $t$ and use the record in its row.
The two final colours are read on $c_{|p|}$ and correspond by
Lemmas~\ref{lem:line} and~\ref{lem:through}. For a mark use the
record just after its own pairing, which stays unchanged along its
locked zero tail. Its final motion sends $u_i$ to $u_j$. The ordinary
case was proved by propagation. This proves \eqref{eq:master} with
the same $h_s$ for every request.

Call an edit \emph{late at $b$} if both its identifiers are at least
$b$. We will use the following local form of the record assertion.
\begin{lemma}\label{lem:germ}
At a mark or a finite stop $t$ which is not a cell endpoint, for
every $b$ all sufficiently close positions in $U$ are either ordinary
or have records extending $\ell(t)$ by edits late at $b$. At either
outer end of $U$ all nearby records have only late edits, provided
the initial cells have closures internal to $U$.
\end{lemma}
\begin{proof}
Only finitely many paired marks have a low identifier in either role.
Each edit acts in the cell in which it was appended and descendants
of that cell. At a finite stop inside its last open cell the preceding
record is therefore common to all nearby nonordinary positions.
Any further low edit is supported inside one of finitely many closed
children containing the corresponding low pairs. The stop is outside
all these closures. For a first stop the same argument uses the initial
cells. At a mark go far enough down its locked tail that the cell
excludes every other one of the finitely many low pairs. The record
at this depth is the mark's final record. At an outer end avoid the
finitely many closed initial cells in question. This proves the lemma
and completes Theorem~\ref{th:sim}.
\end{proof}

\begin{theorem}[Free action on the line]\label{th:free}
Let $\mathcal R$ consist of all triples of an orientation and two
binary colourings of $\Q$ with dense colour classes. There is an
action of the free group on $\mathcal R$ by homeomorphisms of $\R$
such that the generator of each triple has its prescribed orientation,
permutes $\Q$ and matches its two colourings. On a common invariant
dense $G_\delta$ set disjoint from $\Q$ the action is free.
\end{theorem}
\begin{proof}
Use one line, all of $\R$ and the full addresses from digit zero.
Give each triple a distinct binary code. Use the same construction
with constant colours on the compression lines, no height edits and
one trivial transformation. At level zero the standard family can
be taken with the empty code prefix. The insertion and scheduling
arguments are unchanged. The maps permute $W$ as well as the marks.
If a nontrivial reduced word fixed a point of $W$, its successive
letters would trace a nonempty reduced closed walk, excluded by
Lemma~\ref{lem:nocycle}. The generator assignments extend to the
free group by its universal property.
\end{proof}

\begin{corollary}\label{cor:transport}
Write $g_r$ for the generators just obtained and $W$ for their common
invariant set. For every nonempty set $D$ and every family of
permutations $\sigma_r$ of $D$, there is a map $b:W\to D$ with
\[
                    b(g_r x)=\sigma_r(b(x))\qquad(r\in\mathcal R,\ x\in W).
\]
\end{corollary}
\begin{proof}
The permutations extend to an action of the free group on $D$.
Choose one point in each orbit in $W$ and assign it an arbitrary
value in $D$. Transport the value by the action. Freeness makes
the transporting group element unique. No regularity of $b$ is
asserted.
\end{proof}

\section{The graph and its connected subsets}\label{sec:graph}

Choose the simultaneous family of Theorem~\ref{th:sim}. At an interior
point $p(t)$ of an original segment set $H(p(t))=h_{\nu(p)}(t)$.
Every point other than an original tip has a unique such representation.
At a child's entrance use its parent's value. At the tips use the
prescription in Section~\ref{sec:tree}. Consequently
\begin{equation}\label{eq:joint}
 H^{-1}(J)=\{\text{original tips}\},\qquad
 \cl{H^{-1}(q)}=T\quad(q\in J).
\end{equation}
For every nonempty open interval $U\subset(0,1)$ and closed
$F'\subseteq\R\times K$ we have the implication
\begin{equation}\label{eq:intersection}
 \left[\forall t\in U\ \exists z\in G\quad (t,z)\in F'\right]
 \ \Longrightarrow\
 \left[\exists t\in U\setminus v(\A)\quad(t,H(p(t)))\in F'\right].
\end{equation}
Indeed, pull the closed set back along $(c,z)\mapsto(j(c),z)$ from
Lemma~\ref{lem:copies} and apply Lemma~\ref{lem:seed}.
In particular every specified grid value occurs at a finite stop
in every such interval. These occurrences are dense throughout $T$.

\begin{proposition}\label{prop:connected}
The graph $X_T$ is connected.
\end{proposition}
\begin{proof}
Suppose a separation exists. Using distances to the two parts, take
disjoint open sets $O_0,O_1$ in $T\times K$ covering the graph and
meeting it on their respective sides. We say a point in $O_i$ has
colour $i$.

First, at a common tree position there cannot be grid points of opposite
colours in the same plane. Otherwise both witnesses persist on an open
set of tree positions. In it choose a segment piece and a copy
$j(\mathcal C)$ as above. Join the two grid values by a compact connected
$L\subseteq G$ in their plane. The closed subset of $\mathcal C\times L$
left uncoloured by the pullbacks of $O_0,O_1$ meets every vertical
section, since $L$ is connected. It is closed also in $\mathcal C\times K$.
Lemma~\ref{lem:seed} forces the graph at a position $p(j(c))$ to be
uncoloured. This is impossible.

Next suppose opposite-coloured grid witnesses persist on a common
nonempty open set of tree positions in two different planes. Follow
the finite chain of planes from the first to the second. At the first
joint choose, by \eqref{eq:joint}, a tree position in the open set
whose actual height is that joint. The colour there must be the
first colour, since grid points in the first plane approach the joint.
Grid points of the next plane also approach it. Consequently a grid
witness of the first colour in the next plane persists on a smaller
nonempty open set, together with the last witness. Repetition
contradicts the same-plane assertion.

The projections of $O_0$ and $O_1$ onto $T$ are therefore disjoint,
since any overlap would admit grid witnesses by density and openness.
They form an open separation of $T$, a contradiction.
\end{proof}

\begin{definition}
A \emph{pruning} is a nondegenerate convex $S\subseteq T$ satisfying
\begin{equation}\label{eq:dense}
       S\cap H^{-1}(q)\text{ is dense in }S\quad(q\in J).
\end{equation}
A relative tip of $S$ is a point of $S$ which lies strictly between
no two points of $S$.
\end{definition}

\begin{lemma}[Narrow strips]\label{lem:strip}
Let $S$ be nondegenerate and convex, and let $U$ be open in $T$ and
meet $S$. There is a segment $p$ and an open interval $I\subset(0,1)$
with $p(I)\subset S$ and $\{x\in T:x_p\in I\}\subset U$.
\end{lemma}
\begin{proof}
Go from a point of $S\cap U$ towards a different point of $S$.
Take an open piece of this arc on a single segment inside $U$ and
choose a finite stop $r$ on the piece. Only $p(r)$ has $p$-coordinate
$r$, since $r$ is neither zero nor an attachment. By
Lemma~\ref{lem:tree} finitely many directions about $p(r)$ have
intersection inside $U$. The finitely many defining cuts all have
$p$-coordinate different from $r$. Shrink the piece to an open
interval about $r$ missing those coordinates. The segment from any
point of the resulting strip to $p(r)$ cannot pass through a defining
cut, by coordinatewise betweenness.
\end{proof}

\begin{proposition}\label{prop:nec}
If $X_S$ is connected and nondegenerate, then $S$ is a pruning.
\end{proposition}
\begin{proof}
The first projection gives convexity. If \eqref{eq:dense} fails at
$q$, choose an open $U$ meeting $S$ with no height $q$ on $U\cap S$.
Write $K\setminus\{q\}=V_0\sqcup V_1$ for the open separation at that
joint. In the strip of Lemma~\ref{lem:strip} choose finite stops
$a<b$ with heights in $V_0,V_1$, respectively, by \eqref{eq:intersection}.
The two coordinate fibres at $a,b$ are singletons.
On $X_S$, colour points with $x_p<a$ by $0$, those with $x_p>b$
by $1$, and those with $a\le x_p\le b$ by their height side. The last
rule is defined throughout the closed strip. Its values at the ends
agree with the outer rules, so the closed pasting lemma gives a
continuous surjection onto $\{0,1\}$. This contradicts connectedness.
\end{proof}

The converse will follow from a homeomorphism. We record two
consequences of the definition. A pruning has at most countably
many relative tips, since on each original segment its intersection
is an interval and only its ends can be relative tips. It is spanned
by paths between relative tips. Indeed original tips in $S$ are dense.
At a nonterminal point take two different retained directions and
an original tip in each. At a relative tip use the point itself and
any other relative tip. This also applies to $T$.

\section{Matching individual paths}\label{sec:path}

Fix a pruning $S$. We work on oriented paths in $T$ and in $S$, with
arclength increasing from the attachment end to the free end. The
\emph{side direction} at an interior point is the part off the path
projecting to that point. There is at most one such direction. In $S$
we count only its intersection with $S$. Give each internal mark
colour $1$ if this direction is nonempty and colour $0$ otherwise.

\begin{lemma}\label{lem:colours}
Both colours occur densely in the interior of every nondegenerate
path on either side. Every open subarc contains unmarked finite
stops of height $\alpha_n$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
A subarc contains an open piece of a single segment. Marks without
attachments give colour $0$ there, and Lemma~\ref{lem:copies} gives
the stops. For colour $1$ take the inverse image of the open subarc
under path projection. This is relatively open in the tree under
consideration and contains an original tip by \eqref{eq:dense}.
That tip is not interior to the path. Its projection has a retained
third direction, and hence is a mark of colour $1$.
\end{proof}

We first match open paths with a fixed initial motion $g$. At a
matched position $r$ let $\theta_r$ be the motion after the corrections
recorded there. For clarity, a test value $v$ over a source position
$r$ is allowed to be arbitrary at a mark. At an unmarked position it
must equal $H(r)$. This convention includes the height of \emph{every}
point projecting to an internal position, since an unmarked internal
position has no side direction.

\begin{lemma}[Fixed initial motion]\label{lem:patch}
Let $(a,b)_T$ and $(c,d)_T$ be the open interiors of two oriented
paths, the latter in $S$. Suppose $g$ satisfies \eqref{eq:ready} for
the two sets of internal mark identifiers. There is an increasing
homeomorphism of the open arclength intervals, written $r\mapsto r'$,
preserving both mark colours, with $\theta_r=g_{\ell(r)}$ and
\begin{equation}\label{eq:onpath}
                       H(r')=\theta_r H(r).
\end{equation}
Each record uses only matched internal pairs, with no repetition in
either role, and a mark's own pair occurs last. If $r_j\to r$ in
the interior and $v_j$ are allowed test values over $r_j$, then
\begin{equation}\label{eq:localtwo}
 v_j\to H(r)\quad\Longleftrightarrow\quad
 \theta_{r_j}v_j\to H(r').
\end{equation}
As $r_j$ tends to either outer end, the same equivalence holds with
\emph{any} fixed $u\in V$ and $gu$ in place of $H(r),H(r')$.
\end{lemma}

\begin{proof}
We use the following observation repeatedly. If $\theta_j=\lambda_j g$
and each $\lambda_j$ eventually fixes the same neighbourhood of
$gu$, then $\theta_j v_j\to gu$ if and only if $v_j\to u$.
In fact, a bijection fixing a neighbourhood pointwise cannot carry
any other point into it. For products of turns whose two indices
tend uniformly to infinity this observation applies by
Section~\ref{sec:motion}. Here uniformity means that for each bound
all turns in the product are eventually above it, with no bound
required on the number of factors.

\emph{Single segments with finite-stop ends.}
Take $n$ so large that all four ends have left $L_n$ and $g$ fixes
$\alpha_m$ for all $m\ge n$. Neither coordinate interval can cut an
$n$-cell, so both are saturated. On such a piece arclength is an
affine coordinate, increasing or decreasing with the original segment
coordinate. Choose the sign that makes the arclength matching
increasing. Lemma~\ref{lem:colours} and \eqref{eq:ready} give an
actual request. Apply Theorem~\ref{th:sim}.

At an ordinary position or a cell endpoint the source height belongs
to $\mathcal P$, and so does its image under $g$. All turns fix a
common neighbourhood there, proving \eqref{eq:localtwo}. At any
other position apply Lemma~\ref{lem:germ} with a bound large enough
to fix a neighbourhood of $\theta_rH(r)$. Nearby nonordinary records
extend the given record by turns fixing this neighbourhood. At nearby
ordinary points the test value is their own height in $\Orb$, so the
omitted turns of the given record act trivially on its successive
images. Thus one may use $\theta_r$ as the fixed motion in the
observation in either case. The outer-end assertion follows from
the outer-end clause of Lemma~\ref{lem:germ}.

\emph{Single segments with arbitrary ends.}
Choose corresponding bi-infinite increasing sequences of cuts tending
to the ends of each open interval. At each pair choose unmarked
finite stops of the same height $\alpha_n$ fixed by $g$. One first
specifies small open intervals for the two cuts and then uses
Lemma~\ref{lem:colours} at a sufficiently large common level.
Match consecutive gaps by the preceding argument, giving the cuts
empty records. The outer-end assertion for each gap proves continuity
in the sense of \eqref{eq:localtwo} across its cuts. Towards an outer
end the gaps eventually contain none of any fixed finite list of low
identifiers on either side. Hence all edits there are late and the
outer-end assertion holds for the entire interval.

\emph{Changes of original segment.}
The two paths have finitely many internal changes of segment. At
each such change the point is an attachment mark, possibly with its
third direction missing in the pruning. Induct on the sum of the
numbers of changes. Choose a change on either side and match it to
any internal mark of the same colour on the other side. Write the
oriented pair as $i\mapsto j$ and set $g'=\tau_{ij,g(u_i)}g$.
Choose one corresponding pair of unmarked cuts on each side of the
central pair. Their heights in each pair agree and are fixed by
both $g$ and $g'$. Match the two inner gaps with $g'$ and the two
outer ones with $g$ by induction. Each subproblem has fewer changes,
and \eqref{eq:ready} on the inner gaps follows from the two-role
argument. Prefix the central edit to the inner records and use it
alone at the centre. Its two roles cannot be repeated there.
At the centre use the outer-end assertion for $g'$ on both sides.
At the auxiliary cuts the two motions agree on the cut height.
At the original outer ends the initial motion is still $g$.
This proves all the assertions.
\end{proof}

\subsection{Landing at a prescribed free end}
For the global construction the two new paths will run in as yet
unused directions $L,R$ with attachment points $a,c$. We include
all mark identifiers of $L,R$ in \eqref{eq:ready}, including those
off the proposed paths. Suppose $H(c)=gH(a)$, $b\in L$ is an original
tip, and $d\in R$ is a relative tip of $S$. Set $w=H(b)$ and $z'=H(d)$.
We consider either $z'=gw$ or the data of
Lemma~\ref{lem:landing}(ii) with this $w,z'$ and a given stage $k$.

\begin{lemma}\label{lem:path}
Under these assumptions one can match $[a,b]_T$ to $[c,d]_T$
in order, including both ends. At each internal position the
motion has the form $\theta_r=\lambda_r g_j$, where $\lambda_r$
is a finite product of turns from matched pairs on the new paths.
The conclusions about marks, \eqref{eq:onpath} and
\eqref{eq:localtwo} hold. At the initial end the limiting pair is
$H(a),H(c)$ and at the free end it is $w,z'$. Each pair of matched
side directions inherits an admissible motion $\theta_r$ on all
its unused identifiers.
\end{lemma}
\begin{proof}
In the first case use $g_j=g$ throughout. Otherwise use the sequence
of Lemma~\ref{lem:landing}. Project the possible exceptional source
identifier of that lemma onto $[a,b]_T$ if it occurs in $L$. The
projection is strictly before $b$. A different point projecting to
$b$ would put this original tip strictly inside a path, and $b$
itself has no identifier.

Choose paired unmarked cuts tending monotonically to $b,d$, beginning
strictly beyond that projection on the source side. Require equal
heights at each pair, chosen among the $\alpha_n$ fixed by all
$g_j$. This is possible by Lemma~\ref{lem:colours}. Use $g_0$ on the
first gap and $g_j$ on the subsequent gaps in order. At a cut use
either adjacent motion with no record. All these applications of
Lemma~\ref{lem:patch} are legal. On the first gap the initial
admissibility is unchanged. On later gaps every source identifier,
including those in branches projecting into the gap, is different
from the exception, so the postcomposition fixes its current place.
For a common source and target identifier this preserves the
stronger equality in \eqref{eq:ready}.

In each gap one may consequently start with the identifiers of
the gap \emph{and} the side directions projecting into it, and
apply the two-role argument along each record. Neither role used
on the path occurs in a side direction on its respective side.
At an internal mark its final motion sends its own height to the
corresponding height. This proves inheritance, including at changes
of segment. At the joins use the outer-end assertions of
Lemma~\ref{lem:patch}. At the free end the indices of all turns in
the remaining gaps tend uniformly to infinity, by finiteness of the
low identifiers. In a fixed neighbourhood of $z'$ these turns and
their inverses act trivially. Now \eqref{eq:landing} gives the
two-way assertion for arbitrary varying test values. Continuity at
the attachment follows from the first gap.
\end{proof}

\section{The homeomorphism of the whole graph}\label{sec:limit}

\begin{theorem}[Lifting a pruning]\label{th:lift}
For every pruning $S$ there is a homeomorphism $f:T\to S$
satisfying \eqref{eq:two}. Consequently $X_S\cong X_T$. For
nondegenerate $S\subseteq T$, connectedness of $X_S$ is equivalent
to convexity and \eqref{eq:dense}.
\end{theorem}

\subsection{The finite stages}
At any stage we have a betweenness-preserving bijection $f_A:A\to B$
between finite unions of paths forming convex subtrees of $T,S$.
Single points are allowed. The complementary directions on the two
sides are paired. More precisely each remaining piece $L$ is a
direction at some $a\in A$ disjoint from $A$, matched to a direction
$R$ in $S$ at $c=f_A(a)$ disjoint from $B$. These pieces partition
the respective complements. Each pair has a motion $g$ with
$gH(a)=H(c)$ satisfying \eqref{eq:ready} on the identifiers in $L,R$.
We retain the provisional function $E:T\to V$ defined by
\[
 E(t)=H(f_A(t))\quad(t\in A),\qquad
 E(t)=gH(t)\quad(t\in L).
\]
In addition we maintain at every $x\in A$ the condition
\begin{equation}\label{eq:stage}
 t_i\to x\quad\Longrightarrow\quad
 \big(H(t_i)\to H(x)\ \Longleftrightarrow\ E(t_i)\to E(x)\big).
\end{equation}
Initially choose original tips in $T,S$ of the same joint height.
The complements give a single pair of directions with $g=\id$.
Then $E=H$.

\begin{lemma}[Extension in both directions]\label{lem:graft}
At stage number $k$ we may add any specified original tip in $T$
to the domain or any specified relative tip in $S$ to the range,
preserving all the preceding conditions and the earlier matching.
\end{lemma}
\begin{proof}
If the tip is already present do nothing. Otherwise use its unique
unused pair $L,R$. For a specified $b\in L$, choose $d\in R$ of
height $gH(b)$ by \eqref{eq:dense}. This is an original tip by
\eqref{eq:joint}. For a specified $d\in R$ of joint height choose
$b\in L$ of height $g^{-1}H(d)$. If $H(d)\notin J$, first use
Lemma~\ref{lem:landing}(ii) for $g,k,H(d)$ and choose $b\in L$ of
the supplied height $w\in J$. These choices use relative openness of
the directions.

Adjoin the matched paths of Lemma~\ref{lem:path}. Each meets the old
part only at the attachment point. A path joining an old and a new
point passes through that attachment, so the enlarged parts are
convex and betweenness is preserved. Replace $L,R$ by the corresponding
side directions at the colour-$1$ marks of the two paths.
Indeed every remaining point in $L$ projects to the interior of
$[a,b]_T$. Projection to $a$ would put the point outside the direction
of $b$, and projection to $b$ contradicts terminality. The same
argument in $S$ uses the relative terminality of $d$. At each internal
position there is at most one side direction. Its inherited motion is
admissible by Lemma~\ref{lem:path}.

Write $\pi$ for projection to $[a,b]_T$. The new function on $L$ is
\begin{equation}\label{eq:actual}
 E'(t)=\theta_{\pi(t)}H(t)\quad(t\ne b),\qquad E'(b)=H(d).
\end{equation}
Outside $L$ it remains $E$. In \eqref{eq:actual} the height is evaluated
at $t$ itself. Replacing it by the height at $\pi(t)$ would lose
precisely the information needed for inverse continuity on side
directions.

At a new internal point use continuity of $\pi$ and
\eqref{eq:localtwo}. The value $H(t)$ is an allowed test value over
$\pi(t)$, since unequal positions require a side direction and
hence a mark. At $b$ use the free-end conclusion and the exact value
there. At $a$ combine the initial-end conclusion on $L$ with the
old assertion on its complement. Formally one splits a sequence
into the two subsequences and ignores finite parts. At any other
old point a neighbourhood misses $L$, since $\cl L\subseteq L\cup\{a\}$.
Thus \eqref{eq:stage} persists.
\end{proof}

\fig{graft}{One extension, with the old matched subtrees in grey and
the new paths in dark green. The new side directions correspond at
$r,r'$. For a point $t$ on a side direction the motion is selected
at $r$ and acts on $H(t)$. Only one side direction is drawn.}{fig:graft}

\subsection{Exhaustion and a uniform estimate}
Enumerate the original tips and the relative tips, allowing repetitions.
In round $n$ make a forward extension for tip $n$ and a backward
extension for tip $n$ on the other side, both with stage number $n$.
Write $A_n,B_n,E_n$ for the data at the start of the round.
The matched subtrees exhaust $T,S$ because their respective tip sets
span them. The union $f$ of the partial maps is a bijection preserving
betweenness in both directions. By Lemma~\ref{lem:tree} it is a
homeomorphism. It remains to establish the height assertion.

Let $I_n,I'_n$ be the identifier sets in $A_n,B_n$. Even one added
path may account for infinitely many identifiers. Set
\[
 b_n=\sum_{i\in I_n}\rho_i+\sum_{j\in I'_n}\rho_j-4\rho_n .
\]
This is increasing and bounded above by $4$. Write $b_\infty=\sup b_n$.
\begin{lemma}\label{lem:estimate}
For each $z\in V$ and all sufficiently large $n$,
\begin{equation}\label{eq:uniform}
 \sup_{t\in T}\left|d_K(H(f(t)),z)-d_K(E_n(t),z)\right|
 \le b_\infty-b_n .
\end{equation}
\end{lemma}
\begin{proof}
Choose $n$ beyond $N(z)$ and after every identifier below $N(z)$
occurring on the relevant side has been covered on that side.
In one extension the change from $g$ to $g_j$ costs at most $\rho_n$
in distance to $z$ by \eqref{eq:landcost}, including at the free end.
For a point of the new path or a point in a new side direction,
each subsequent turn in its record costs at most $\rho_i+\rho_j$.
Both identifiers are new in their respective roles, and neither role
is repeated in the record. This bounds the change for each point by
$\rho_n$ plus the two sums over the newly covered identifiers, with
the \emph{same bound} for all points. The two extensions give
\[
 |d_K(E_{n+1}(t),z)-d_K(E_n(t),z)|\le b_{n+1}-b_n
\]
since $4(\rho_n-\rho_{n+1})=2\rho_n$. Telescope up to any later
round. For each $t$ take a later round containing $t$, when its
output has the final value. This gives \eqref{eq:uniform}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:lift}]
Fix $x\in T$. Choose $m$ so that $A_m$ contains $x$ and a point in
each direction at $x$. There are at most three. From then on no
extension can attach at $x$. Indeed an unused direction there would
be disjoint from $A_m$. Each subsequent modification is confined to
a direction whose closure misses $x$. For each \emph{fixed} $n\ge m$
there are only finitely many modifications up to round $n$, so $E_n$
and $E_m$ agree near $x$. This neighbourhood may shrink with $n$.

Set $z=H(f(x))=E_m(x)$. Given any tolerance, first choose $n$ making
the right side of \eqref{eq:uniform} smaller than that tolerance,
then use the neighbourhood just obtained. It follows that
\[
 \lim_{t\to x}\big(d_K(H(f(t)),z)-d_K(E_m(t),z)\big)=0.
\]
Condition \eqref{eq:stage} at the fixed stage $m$ proves both
directions of \eqref{eq:two}. Thus the graph lift is a homeomorphism.
Propositions~\ref{prop:connected} and~\ref{prop:nec} give the
connectedness equivalence.
\end{proof}

\section{Small inductive dimension and the Euclidean realization}\label{sec:dim}

We give the separation argument explicitly. It yields the
three-dimensional embedding directly, in the dimension-one case of
the classical embedding theorem \cite[Theorem~1.11.4]{Eng}.

\begin{proposition}\label{prop:embed}
Let $M$ be a separable metric space covered by countably many relatively
closed sets $C_j$. Suppose each $C_j$ admits an embedding
$(p_j,q_j):C_j\to\R^2$ with $p_j$ injective. Then $\ind M\le1$ and
the embeddings into $\R^3$ are dense among bounded continuous maps
in the uniform metric.
\end{proposition}

\begin{proof}
For $Z\subseteq M$ write $D_M(Z)$ if, for each disjoint closed pair
$A,B$ in $M$, there are disjoint open neighbourhoods $U,V$ of $A,B$
with $Z\subseteq U\cup V$.

\emph{Zero-dimensional pieces.}
The condition $D_M(Z)$ is equivalent to $Z$ having a clopen base.
One direction follows by separating a point from the complement of
an open neighbourhood. Conversely choose disjoint closed neighbourhoods
$A',B'$ of $A,B$. Cover $Z$ by countably many relatively clopen sets
each missing one of $A',B'$. Subtract earlier members in order to
obtain a disjoint clopen refinement. Group its pieces into two sets
$Z_A,Z_B$, the first missing $B'$ and the second missing $A'$.
Then $A\cup Z_A$ and $B\cup Z_B$ are separated, in the sense that
neither meets the closure of the other. In a metric space they have
disjoint open neighbourhoods, for example by comparing distances.

If each $Z_i$ is closed in $M$ and satisfies $D_M(Z_i)$, then
$D_M(\bigcup_i Z_i)$ holds. Start with $A,B$ and at stage $i$
separate the current closed pair by $U,V$ covering $Z_i$.
Adjoin $Z_i\setminus V$ to the first closed set and
$Z_i\setminus U$ to the second. These enlarged closed sets are
disjoint. Replace them by disjoint closed neighbourhoods. The two
increasing unions of interiors give the required open sets.

On the chart of $C_j$ take countably many dense vertical levels.
Each vertical line meets the image in at most one point. Choose
countably many dense horizontal levels avoiding the second coordinates
of these points. The trace of a horizontal line embeds, by the first
coordinate, in a line missing a dense set, hence has a clopen base.
Each line trace is closed in $M$. The remaining part of this chart
has a clopen base of rectangles with sides at the selected levels.
Let $Z$ be the union of all line traces in all charts. The preceding
closed-union argument gives $D_M(Z)$. In $M\setminus Z$ each
$C_j\setminus Z$ is relatively closed and inherits a clopen base
from its chart remainder. Applying the same argument there and then
the clopen-base equivalence gives $D_M(M\setminus Z)$.

Separate a point from the complement of any open neighbourhood by
$U,V$ covering $Z$. The boundary of $U$ lies in $M\setminus Z$
and therefore has a clopen base. This is $\ind M\le1$.

\emph{Simultaneous separation.}
For a finite list of disjoint closed pairs $(A_i,B_i)$ we can choose
continuous $u_i:M\to[0,1]$, zero on $A_i$ and one on $B_i$, such
that at any point at most one $u_i$ is strictly between zero and one.
First choose disjoint open neighbourhoods $L_i,R_i$ leaving pairwise
disjoint remainders $P_i=M\setminus(L_i\cup R_i)\subseteq Z$.
In the induction step let $P$ be the finite union of the earlier
remainders. Use $D_M(Z)$ to split $P$ between the two sides of the
new closed pair, enlarging it by the two closed pieces as above.
Use $D_M(M\setminus Z)$ on this enlargement. Its remainder avoids
$P$ and is contained in $Z$.

Choose pairwise disjoint open neighbourhoods $W_i$ of the finitely
many $P_i$. The closed sets
\[
 A_i\cup\big(M\setminus(W_i\cup R_i)\big),\qquad
 B_i\cup\big(M\setminus(W_i\cup L_i)\big)
\]
are disjoint. Apply Urysohn's lemma to them. Only on $W_i$ can
the resulting $u_i$ take intermediate values.

\emph{Three coordinates.}
Use the maximum norm. For a bounded continuous $f:M\to\R^3$ take
$A\ge\|f\|_\infty$, $t_i=f_i+A$, $\delta>0$, and $N\delta>2A$.
Simultaneously separate the pairs
$\{t_i\le k\delta\}$ and $\{t_i\ge(k+1)\delta\}$ for
$i=1,2,3$ and $0\le k\le N$ by functions $u_{ik}$ as above.
Put
\[
     g_i(x)=\max_{0\le k\le N}(k+1)\delta\,u_{ik}(x)-A .
\]
A nonzero term in the maximum is at most $t_i+\delta$. If
$l=\lfloor t_i/\delta\rfloor>0$ the term with $k=l-1$ attains
$l\delta$, and if $l=0$ the bound from below is automatic.
Thus $\|g-f\|_\infty\le\delta$. At every point at least two
coordinates of $g$ lie in $\delta\N-A$.

For any disjoint closed pair $C,D$, let $u:M\to[0,1]$ be zero on
$C$ and one on $D$. The map
\[
              G'=g+\tfrac12\delta u(1,1,1)
\]
is within $3\delta/2$ of $f$. At $x\in C,y\in D$ there is at
least one coordinate in which both grid conditions hold. After
translation that coordinate separates their values by at least
$\delta/2$. The bounded continuous maps separating $C,D$ by a
positive distance therefore form a dense open set.

Take a countable base $(U_i)$ and use all pairs
$\cl{U_i},M\setminus U_j$ with $\cl{U_i}\subseteq U_j$.
The Baire theorem in the complete space of bounded continuous maps
gives a dense intersection. Every map in it is an embedding. Indeed,
given $x\in U$ open, choose $x\in U_i\subseteq\cl{U_i}\subseteq
U_j\subseteq U$. A sufficiently small ball about the image of $x$
has inverse image in $U_j$. This gives injectivity and continuity
of the inverse on the image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The values of $H$ lie in $J$ together with the $\widehat\Gamma$-images
of the grid lines, the reserved $\alpha_n$ and the places $u_i$.
For finite stops this follows inductively from the construction of
the pattern collections. The other two cases follow from
\eqref{eq:heights}. These are countably many closed curves homeomorphic
to real lines and singletons. Here closedness of a grid line follows
also from completeness of its isometric parametrization.

Intersect $X_T$ with each product of an original closed segment
and one of these closed pieces. The two real coordinates on a product
give an embedding of its trace with the first coordinate injective.
Consequently Proposition~\ref{prop:embed} applies. The nondegenerate
connected graph cannot have a clopen base, so its dimension is exactly
one. Let $X$ be its image under an embedding into $\R^3$. Every
nondegenerate connected subspace of $X$ pulls back to $X_S$ for a
pruning $S$, and is homeomorphic to $X$ by Theorem~\ref{th:lift}.
\end{proof}

\section{Non-cut points and arbitrary deletions}\label{sec:structure}

In this section we identify $X$ with $X_T$ and put
$\iota(t)=(t,H(t))$. For a point $x$ of a pruning $S$, the
topological components of $X_S\setminus\{\iota(x)\}$ are precisely
\begin{equation}\label{eq:components}
 X_{S\cap D_x(y)}\qquad (y\in S\setminus\{x\}),
\end{equation}
with duplicate sets omitted. Indeed each indicated part is the trace
of a relatively open convex subset, which inherits
\eqref{eq:dense}. Its trace is connected by Theorem~\ref{th:lift}
or is a singleton. Conversely a connected subset spanning two
directions must project across $x$. In particular, relative tips
correspond exactly to non-cut points. Betweenness is recovered from
the graph topology alone, since for distinct $x,y,z\in S$ the
condition $x\in[y,z]_T$ means that deleting $\iota(x)$ separates
$\iota(y)$ and $\iota(z)$ into different components.

\subsection{Counting connected sets}
Each pruning is determined by a sequence enumerating its relative
tips, with repetitions allowed, because it is the union of paths
between them. Since $|T|=\ccont$, there are at most
$\ccont^{\aleph_0}=\ccont$ prunings. For $0<t<1$ the sets
\[
 S_t=\{x\in T:x_\varnothing<t\}
\]
are nondegenerate open convex sets, hence prunings. The $X_{S_t}$
form a strictly increasing chain of proper connected subspaces. Each
has a complement of cardinality $\ccont$ by looking just at the
remaining root positions. This proves the exact cardinality in
Theorem~\ref{th:structure}, including the lower bound for proper
subspaces. It also exhibits a difference from the countable-complement
condition in \cite{R58}.

\begin{remark}
For any nondegenerate connected separable metric space satisfying
\eqref{eq:H}, the upper bound follows also by counting continuous
self-maps, which are determined by their values on a countable dense
set. In particular for any connected $A$ one has
$2^{|\cl A\setminus A|}\le\ccont$, since between $A$ and $\cl A$
every intermediate set is connected. Thus if $2^{\aleph_1}>\ccont$,
every such difference is countable. The path description gives a
more specific encoding for the present example.
\end{remark}

\subsection{Compact subsets}
The set $X_{S_t}$ is a nonempty proper open subset of $X$ homeomorphic
to $X$. If $X$ were compact this copy would also be closed, a
contradiction. Now let $C$ be a compact subset containing a
nondegenerate connected subset $A$. Its closure in $X$ is compact,
connected and nondegenerate, contradicting \eqref{eq:H}. Thus every
compact subset is totally disconnected, as asserted. A compact
connected image is therefore a singleton whenever nonempty.

There is a related countable closed cover. Restrict the graph to each
original closed segment. Each restriction is closed in $X$ and
totally disconnected, because a nondegenerate connected part would
have to contain points at every joint height by
Proposition~\ref{prop:nec}. The segment contains at most two original
tips. This applies also to every connected copy, via a homeomorphism.

\subsection{Fibres over the joints}
Enumerate the distinct joints as $q_j$, $j\in\N$, and put
$B_j=\{(x,H(x)):H(x)=q_j\}$. By \eqref{eq:joint} and
\eqref{eq:components} they partition $N(X)$. They are closed in $X$
by continuity of the second projection and countable since all their
points are original tips. Every nondegenerate connected $X_S$ meets
each $B_j$ by \eqref{eq:dense}, so $X\setminus B_j$ is totally
disconnected. In particular every point has a totally disconnected
open neighbourhood, by choosing a fibre missing it.

The projection of $X_S\cap B_j$ is a dense subspace of $S$, and
on this fibre projection is an isometry for the maximum product
metric. A dense subset of a nondegenerate connected metric space
has no isolated points. Indeed any neighbourhood of one of its points
contains an open set away from that point, which meets the dense
subset. Thus $X_S\cap B_j$ is countable, nonempty and has no isolated
points. Also $N(X)$ is dense in $X$, since one can approximate a
given height by a joint and then approximate any tree position by an
original tip of that joint height. The same argument about isolated
points applies to $N(X)$.

We use the classical characterization of the rationals
\cite{Sierpinski}. For completeness we give the particular proof used
to obtain this step in the formalization.

\begin{lemma}\label{lem:rat}
A nonempty countable metric space $M$ with no isolated points is
homeomorphic to $\Q$.
\end{lemma}
\begin{proof}
Every point has arbitrarily small clopen balls, by avoiding the
countable set of distances from that point. Schedule all triples
$(x,b,k)\in M\times\{0,1\}\times\N$ infinitely often. At step $i$
choose a different $y$ agreeing with $x$ in the preceding finitely
many binary coordinates, whose common fibre is a neighbourhood of $x$.
Use a clopen ball about $x$ of radius less than $1/(k+1)$ missing $y$.
Assign bit $b$ inside and $1-b$ outside.

The binary codes separate points. Order their range lexicographically.
At every point and after every prescribed prefix there are points
on both sides sharing that prefix, by the two scheduled values of $b$.
This gives density of the order and absence of endpoints. A countable
dense linear order without endpoints is order isomorphic to $\Q$.
The map into that order is continuous because strict comparison is
witnessed by finitely many clopen coordinates. Conversely a sufficiently
long prefix confines the point to an arbitrarily small ball, and the
two-sided approximation puts an order interval about the point inside
the prefix. Thus the inverse is continuous.
\end{proof}

We obtain $X_S\cap B_j\cong\Q$ and $N(X)\cong\Q$. Equation
\eqref{eq:components} concerns endpoints relative to $S$, whereas
$X_S\cap B_j$ uses original tips of $T$. These two descriptions need
not pick out the same set.

\subsection{The deletion criterion}
Let $D\subseteq N(X)$ and put $S=\iota^{-1}(X\setminus D)$. This set
is convex because no original tip is strictly between two tree points.
It is dense in $T$, since every open piece of a segment contains a
point which is not a tip. In particular it has at least two points.
For each $j$, the projection of $B_j\setminus D$ is
$S\cap H^{-1}(q_j)$. Its density in $S$ is equivalent to its density
in $T$, as $S$ is dense. The latter in turn is equivalent to its
density in $H^{-1}(q_j)$, using \eqref{eq:joint}. Projection restricted
to $B_j$ is a homeomorphism. Thus Theorem~\ref{th:lift} gives exactly
\eqref{eq:delete}. This argument allows arbitrary subsets of $N(X)$.

For every $j$ partition $B_j$ into countably many disjoint dense
sets $B_{ji}$. For example, enumerate the pairs of a nonempty basic
open set and an index, assigning a fresh point each time to the
corresponding class, and put unused points in the first class.
This is possible because there are no isolated points. Then
$F_i=\bigcup_j B_{ji}$ is dense in $X$ and meets each $B_j$ densely.
If $D$ misses one $F_i$, \eqref{eq:delete} holds. Theorem~\ref{th:main}
identifies the surviving space. Transport all these conclusions by
a homeomorphism onto any nondegenerate connected subspace. This
completes the proof of Theorem~\ref{th:structure}.

\begin{corollary}
There is a countable dense set $A$ of non-cut points such that
$X\setminus D\cong X$ for every $D\subseteq A$. In the same $X$,
removing a closed copy of $\Q$ consisting of non-cut points can leave
a totally disconnected space.
\end{corollary}
\begin{proof}
Take $A=F_0$ and retain $F_1$. For the second assertion remove $B_0$.
\end{proof}

\section{Category on the parameter arcs}\label{sec:category}

The common assignment has a feature that would be lost if one
assigned a single fixed height to all ordinary addresses. We state
it for the segment functions of \eqref{eq:heights}. Category in this
section is measured in the parameter, not in the graph.

\begin{theorem}\label{th:category}
For every $s\in\N$, $z\in\Orb$ and nonempty open interval $U$,
\[
         U\cap A_{s,z}\quad\text{is nonmeagre},\qquad
 A_{s,z}=\{t\in W:h_s(t)=z\}.
\]
On any nonempty open subarc of a nondegenerate parameter path, the
inverse image under $H$ of any subset of $K$ separating two members
of $\Orb$ fails to have the Baire property. In particular there is
no height $z_*$ for which the inverse image of every neighbourhood is
comeagre on some fixed nonempty open subarc.
\end{theorem}
\begin{proof}
Since $W$ is comeagre and $\Orb$ is countable, at least one fibre
$A_{s,z}$ is nonmeagre. At any chosen positive depth it has a
nonmeagre intersection with some cell of that depth.

For $g\in\Gamma$ erase from its word all moves in the root plane.
The new word acts on $\mathcal P$ exactly as $g$ does, since every
root move fixes that region pointwise and the other moves preserve
it. The new word fixes all places in the root, so it is admissible
between any two cells of the same sufficiently large depth, on any
two lines. Use any dense mark colourings. The ordinary part of
Theorem~\ref{th:sim} carries the intersection of $A_{s,z}$ with
the first cell onto the intersection of $A_{s',gz}$ with the second.
Meagreness of these subsets is invariant under the interval
homeomorphism, since the intervals are open in $\R$.

Consequently the property of having a nonmeagre fibre on some
line holds for $z$ if and only if it holds for $gz$. For the reverse
direction first find a nonmeagre target cell and then use the inverse
interval homeomorphism. The equivalence extends to
$\widehat\Gamma$, hence to the whole orbit. Taking $g=\id$ and
placing the target cell inside the given $U$ proves the first assertion.

Every open subarc contains a single-segment open piece in affine
coordinates. Thus both the specified inverse image and its complement
are nonmeagre in every open part. A set with the Baire property
differs from an open set by a meagre set. If that open set is empty
the set is meagre, and otherwise its complement is meagre on a
nonempty open part. Both alternatives are excluded. Finally, given
$z_*$, take a member of $\Orb$ different from $z_*$ and delete it
from $K$ to obtain the required neighbourhood.
\end{proof}

\subsection{Two obstructions for other height assignments}
We explain the role of the construction by comparing it with two
simpler prescriptions. Assume for this paragraph that a height
assignment on the same parameter tree satisfies the connectedness
criterion of Theorem~\ref{th:lift}, with the same prescription of
joint heights at the original tips. We require only the criterion,
without assuming that all prunings have homeomorphic graphs.

By the proof of \eqref{eq:components}, a graph homeomorphism between
two prunings preserves betweenness of their parameter points. Its
underlying bijection is a tree homeomorphism by the direction subbase.
In particular it induces an interval homeomorphism on each
nondegenerate parameter path. Two consequences follow.

\begin{proposition}\label{prop:obstructions}
Each of the following prescriptions prevents \eqref{eq:H}.
\begin{enumerate}
\item All trivalent points have one height $a$ different from the
height of every original tip.
\item For a fixed height $a$ different from every original tip height,
the fibre at $a$ contains a dense $G_\delta$ on each nondegenerate
parameter path.
\end{enumerate}
\end{proposition}
\begin{proof}
In (i), being trivalent is detected by the number of components after
deletion. In the original graph no non-cut point is in the closure
of the trivalent points, by the second projection. At a trivalent
point keep the point and just one of the two directions along its
parent segment. This is a pruning. Indeed the direction is open and
convex, has dense tips of every joint height and accumulates at the
retained point. The point is now a relative tip, yet is approached
in the graph by trivalent points of the retained segment, which have
height $a$. The two graphs cannot be homeomorphic.

In (ii), the fibre at $a$ is preserved by every such homeomorphism.
At a point of this height take a path starting there. Intersect the
dense $G_\delta$ on its interior with the inverse image of the one
on the corresponding path. By Baire, points of the intersection
approach the given endpoint. They converge in the source graph,
and continuity forces the image endpoint to have height $a$ too.
Apply the same argument to the inverse. Cut a segment at an interior
point of height $a$ and keep this point and one direction.
The resulting pruning has a relative tip of height $a$, which the
original graph lacks.
\end{proof}

In the constructed graph the trivalent points form a closed discrete
subspace. Their distinct heights $u_i$ can accumulate only at the
omitted origin. Theorem~\ref{th:category} rules out the second
prescription on every open subarc.

\section{A restriction on indecomposable compactifications}\label{sec:compact}
There is a reason to allow a counterexample whose proper connected
subsets can omit open sets. We give here a separate argument that
preceded the construction. A continuum is a nonempty compact connected
metric space. It is \emph{indecomposable} if it is not the union of two
proper subcontinua. We use $\mathcal M$ for the ideal of meagre sets
in Baire space and put $\nu_0=\cov(\mathcal M)$, its covering number.

\begin{theorem}\label{th:compact}
Let $Y$ be a nondegenerate connected separable metric space with an
indecomposable metric compactification. It is covered by at most
$\nu_0$ relatively closed nowhere dense sets $D$ such that
$Y\setminus E$ is dense and connected for every $E\subseteq D$.
If $Y$ satisfies \eqref{eq:H}, then $\nu_0=\ccont$.
If $\nu_0<\operatorname{cf}(\ccont)$, then $Y$ contains
$2^{\ccont}$ homeomorphism types of nondegenerate connected subspaces.
\end{theorem}

\begin{proof}
\emph{Recording local separations.}
Start with the given compactification $K_0$ in the Hilbert cube.
Enlarge the family of coordinates on $Y$ in countably many rounds.
At each round consider the inverse images $F$ of finite unions of
closed rational cylinders and the inverse images $U,V$ of finite
unions of open rational cylinders in the coordinates so far. For
each triple for which a continuous map $F\to\{0,1\}$ exists taking
values $0,1$ on $F\cap U,F\cap V$, respectively, choose one and
extend it to a continuous $[0,1]$-valued function on $Y$ by the Tietze
extension theorem. Add all these functions as coordinates. Take the
closure $K'$ in the final countable cube.

The projection $K'\to K_0$ has singleton fibres over $Y$. Indeed a
sequence from $Y$ converging in $K'$ to a point over $y\in Y$
converges in the original topology to $y$. Hence any proper closed
subset of $K'$ misses a point of $Y$ even after projection. Thus a
decomposition of $K'$ would give one of $K_0$.

The new compactification has the following property. Suppose $O$
is open in $K'$, a subcontinuum $C\subset O$ meets open sets
$U_0,V_0\subseteq O$, and $Y\cap O$ is continuously coloured in
two colours. It cannot be constantly zero on $Y\cap U_0$ and constantly
one on $Y\cap V_0$. Otherwise take a finite union of closed cylinders
inside $O$ containing $C$ in its interior. Choose open cylinders inside
that interior meeting $C$ in $U_0,V_0$, respectively, with each
cylinder contained in the indicated open set. These finitely many
coordinates were all available by some finite round. The coordinate
then added for this triple is binary on the closure of the closed
cylinder trace, hence on $C$, and takes both values on $C$ by
density. This contradicts connectedness.

\emph{Disjoint choices.}
For each pair of nonempty open sets $U,V$ in $K'$ there are
pairwise disjoint open sets $O_j$, each containing a subcontinuum
meeting both $U,V$. We recall the argument. The composant of $x$
is the union of all proper subcontinua containing $x$. In an
indecomposable metric continuum the composants are disjoint or equal,
dense and meagre \cite{Lipham}. Indeed two intersecting proper
subcontinua have proper union. Density follows by taking the component
of $x$ in the complement of a small open set with closure in a prescribed
target and missing $x$. That component hits its boundary by boundary
bumping. For meagreness, take these components for all basic open
sets missing $x$ and with nonempty interior. They cover the composant
and are nowhere dense by the characterization of indecomposability
by empty interiors of proper subcontinua.

There are therefore uncountably many composants. In each choose a
proper subcontinuum meeting both $U,V$. Uncountably many of these
avoid a common nonempty basic open set. Select a sequence in distinct
composants and pass to a Hausdorff convergent subsequence by compactness
of the hyperspace of nonempty compact subsets of $K'$. The limit is
connected and still avoids the specified open set, hence is proper.
It meets at most one of the selected continua. Discard that term.
Each remaining continuum has positive distance from the others taken
together, since adjoining the limit makes their union compact. Open
neighbourhoods of radii less than one third of these distances work.

\emph{The covering.}
Enumerate pairs of nonempty basic open sets as $(U_n,V_n)$, and
let $(O_{nj},C_{nj})_j$ be the choices just made for row $n$.
For $f\in\N^\N$ put
\[
 Y_f=Y\cap\bigcup_n O_{n,f(n)},\qquad D_f=Y\setminus Y_f .
\]
The open set $Y_f$ is dense. In a putative separation choose a
basic open set for each colour, each meeting $Y_f$ and monochromatic
on its trace there. At the row for this pair the local separation
property applied inside $O_{n,f(n)}$ gives a contradiction. Thus
$Y_f$ is connected, as is every intermediate set between $Y_f$
and $Y$.

By the eventual-difference characterization
\cite[Theorem~5.9]{Blass}, there is a family of $\nu_0$ functions
such that every $a\in\N^\N$ is eventually different from one member.
Close the family under finite changes, so that the difference may
be required everywhere. For $y\in Y$ let $a_y(n)$ be the unique
$j$ with $y\in O_{nj}$, if any, and zero otherwise. A function
differing everywhere from $a_y$ puts $y$ in $D_f$. This proves the
covering assertion.

\emph{Counting.}
We have $|Y|=\ccont$, by separability and a distance function.
Each fixed homeomorphism type has at most $\ccont$ copies in $Y$,
by counting continuous maps from a separable representative.
If \eqref{eq:H} holds then $2^{|D_f|}\le\ccont$ for every $f$.
Suppose $\nu_0<\ccont$. Some $D_f$ has size at least $\nu_0$, since
otherwise the union has size at most $\nu_0$. Hence $2^{\nu_0}\le\ccont$.
Coding a subset by all its intersections with the cover gives
\[
 2^\ccont\le\prod_{f}2^{|D_f|}\le\ccont^{\nu_0}
 =2^{\nu_0}\le\ccont ,
\]
a contradiction. If $\nu_0<\operatorname{cf}(\ccont)$, some $D_f$
has size $\ccont$. Its arbitrary deletions give $2^\ccont$ different
connected subspaces and hence as many types.
\end{proof}

\begin{corollary}
Under the compactification hypothesis of Theorem~\ref{th:compact},
if every nondegenerate connected subspace has countable complement,
then $\cov(\mathcal M)=\ccont$ and
$\operatorname{non}(\mathcal M)=\aleph_1$.
\end{corollary}
\begin{proof}
All $D_f$ are countable, including for functions outside the chosen
family. The covering gives the first equality. For
$|A|<\operatorname{non}(\mathcal M)$ the dual characterization
in \cite[Theorem~5.9]{Blass} gives one function eventually different
from every $a_y$ with $y\in A$. Its countably many finite changes
give sets $D_f$ covering $A$. Thus every such $A$ is countable.
\end{proof}

The example in Theorem~\ref{th:main} admits no indecomposable metric
compactification, irrespective of the values of these cardinals.
Indeed the traces of $x_\varnothing<2/3$ and $x_\varnothing>1/3$
are connected, cover the space, and each misses a nonempty open set.
Their closures in any compactification are proper and connected.
This also holds in every nondegenerate connected copy.

\section{Connected partitions under cardinal assumptions}\label{sec:part}

We record two further restrictions that help explain the use of a
tree with countably many cutting tests. They concern \emph{arbitrary}
spaces satisfying \eqref{eq:H}. Neither the statements nor their
extra hypotheses enter the proof of Theorem~\ref{th:main}.

Let $\mathfrak b$ be the least size of a family in $\N^\N$ unbounded
under eventual domination. In this section $Y$ is a nondegenerate
connected separable metric space satisfying \eqref{eq:H}, and we assume
\begin{equation}\label{eq:M}
       2^{\aleph_1}>\ccont,\qquad \mathfrak b>\aleph_1 .
\end{equation}
Two consequences will be used. Every connected subset misses at
most countably many points of its closure, by the counting remark
in Section~\ref{sec:structure}. Also, in an $\aleph_1$-indexed list
of functions $\N\to\N$, an uncountable sublist has a common pointwise
upper bound. Take an eventual upper bound and use one of its countably
many finite modifications.

\begin{theorem}\label{th:parts}
Under \eqref{eq:M} the following assertions hold.
\begin{enumerate}
\item If $A\subseteq Y$ has only countably many relatively clopen
sets, then $Y\setminus A$ has only countably many components. This
applies in particular to compact $A$ and to finite unions of connected
sets.
\item There is a countable family of partitions of $Y$ into two
connected sets with countable common boundary such that for each
$P\subseteq Y$ of cardinality $\kappa$ of uncountable cofinality
some partition has $\kappa$ points of $P$ in the interior of each side.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{A component construction.}
Temporarily let $Z$ be connected, $A\ne\varnothing$ and
$F=Z\setminus A$ second countable. Form a tree starting at $F$.
Split each disconnected node into two nonempty relatively clopen
parts. At limits take intersections and discard empty nodes.
All nodes are closed in $F$. Each branch traced by a point has only
countably many strict steps. Each step consumes a new basic open set
meeting the parent and missing the chosen child. Thus recursion up to
the first uncountable ordinal suffices. The terminal nodes are precisely
the components, since no split separates points of a connected set.

For a finite union $B$ of nodes, including the empty union, every
nonempty clopen subset of $Z\setminus B$ meets $A$. For a single
node this follows by induction. It holds at the root. For a split
$G=G_0\sqcup G_1$, a clopen set in $Z\setminus G_0$ avoiding $A$
must lie in $G_1$ by restriction to $Z\setminus G$. The siblings are
separated, so this set is clopen in $Z$, hence empty. At a limit,
restrict to the complements of the earlier nodes. For a finite union
discard contained terms. At the first branching of the remaining terms,
write $B=B_0\cup B_1$ with $B_i\subseteq G_i$. A clopen set avoiding
$A$ lies in $G$ as before. Its two parts in the siblings are clopen
in $Z\setminus B$, and the part in $G_i$ remains clopen on restoring
$B_{1-i}$ by separation of the siblings. Induction on the number
of terms proves the assertion. The empty union uses connectedness
of $Z$.

It follows that any continuous binary colouring of $Z\setminus B$
is determined by its restriction to $A$. Also, given a finite set
$D\subset F$, the components avoiding $D$ can be covered by countably
many nodes avoiding $D$. For nonempty $D$ take the first node avoiding
$D$ along each relevant branch. It must be a child of a node on the
branch of some member of $D$, by finiteness. For empty $D$ use the root.

\emph{Proof of (i).}
Take $Z=Y$ and assume $A\ne\varnothing$. For each nonconstant
continuous binary colouring $u$ of $A$, consider the family of all
finite node unions $B$ for which $u$ extends continuously as a binary
colouring to $Y\setminus B$. If this family and its intersection
are nonempty, mark one point of the intersection. Include all marks
in a countable dense sequence $(d_i)$ of $Y$.

If there are uncountably many components of $F$, choose representatives
of $\aleph_1$ different components missing the sequence. For each
$n$ use the countable cover above for $D=F\cap\{d_0,\ldots,d_n\}$.
Record for each representative the index of a covering node in
each row. By the pointwise bound, an uncountable set $P'$ of these
representatives is covered, in each row, by a finite union $B_n$
avoiding $d_0,\ldots,d_n$.

If $Y\setminus P'$ were disconnected, take a nonconstant binary
colouring there. Its restriction $u$ to $A$ must be nonconstant,
since otherwise restriction to each $Y\setminus B_n$ forces the
same constant on the dense sequence. All $B_n$ belong to the family
for $u$, so that family has empty intersection by the mark rule.
Its extensions agree on overlaps by the finite-union assertion,
and glue to a binary function on $Y$. It is continuous at each
point of $F$, since the omitted node union is closed in $F$ and
misses that point. It agrees with the original colouring on the
dense sequence, hence everywhere on $Y\setminus P'$ by continuity
there, with agreement on $A$ given. At a point of $A$ take an open
neighbourhood monochromatic on $Y\setminus P'$. A different colour
at an omitted point would contradict continuity there and density.
This yields a separation of $Y$. We have thus found a dense connected
set missing uncountably many points, a contradiction.

\emph{Passing to a compactification.}
For every nonempty compact connected $T'\subseteq\beta Y$, the
space $Y\setminus T'$ has at most countably many components.
Otherwise apply the component construction to $Z=Y\cup T'$ with
retained set $T'$. Choose $\aleph_1$ representatives avoiding the
components containing members of a countable dense sequence of $Y$.
By regularity and the Lindel\"of property of $Y\setminus T'$, we
can keep uncountably many of them in an open $W'\subseteq\beta Y$
with $\cl{W'}\cap T'=\varnothing$. Repeat the row argument, keeping
an uncountable set $P'\subset W'$ and avoiding successive initial
segments of the sequence. The sets $Z\setminus B_n$ are connected
since $T'$ is connected. They have common subset $T'$ and their
union contains the dense sequence. Hence $Z\setminus P'$ is connected.
A binary separation of $Y\setminus P'$ would extend to this space.
Extend its restriction to $Y\setminus W'$ to a $[0,1]$-valued
function on $Y$, then to $\beta Y$. It is binary off $\cl{W'}$
by density and agrees there with the original colouring on $Y$.
Paste on the open sets off $\cl{W'}$ and off $T'$. This gives the
same contradiction as in (i).

\emph{Proof of (ii).}
First it suffices to split an uncountable $P$ into two uncountable
parts. Reduce to size $\aleph_1$ and discard the countably many points
having a neighbourhood meeting $P$ only countably. Suppose no connected
partition splits this remaining $P$ into two uncountable parts.
Then no two disjoint connected sets can each meet $P$ uncountably.
Indeed if $A$ is connected and $D$ a component of $Y\setminus A$,
then $Y\setminus D$ is connected. To check this last fact, a clopen
part $B$ of $Y\setminus D$ missing $A$ would make $B\cup D$
connected. Otherwise a nonempty clopen piece of $B\cup D$ missing
$D$ would be clopen also in $Y\setminus D$ and separated from $D$
because $D$ is closed in $Y\setminus A$. It would be clopen in $Y$.
Connectedness of $B\cup D$ contradicts maximality of $D$ if $B$ is
nonempty.

For every compact connected $L\subseteq\beta Y$ we now have
\begin{equation}\label{eq:dich}
                 P\subseteq L\quad\text{or}\quad
                 |P\cap L|\le\aleph_0 .
\end{equation}
If $P\setminus L$ is nonempty it is uncountable by the thinning
of $P$. The compactification argument then gives a component $C$ of
$Y\setminus L$ containing uncountably many selected points. If
$P\cap L$ is uncountable, apply (i) with $A=C$ to find a second
connected set disjoint from $C$ meeting $P$ uncountably.

Take a minimal compact connected $T'\subseteq\beta Y$ containing
$P$, by intersections of chains. Every proper subcontinuum of $T'$
meets $P$ only countably. We claim that for any nonempty open $U$
in $\beta Y$ and open $V$ meeting $P$, some compact connected $J'$
meets both and only countably many points of $P$. If $U$ meets $T'$,
start at a point of $U\cap T'$ and use boundary bumping in $T'$
towards a small open set with closure inside $V$, or use a singleton
if the point lies in $V$. Boundary bumping here holds for compact
Hausdorff connected spaces, since components in a closed subset
are quasi-components. A component missing the boundary could be
separated from it by a relatively clopen neighbourhood, giving a
nontrivial clopen set of the whole space.

If $U$ misses $T'$, take $x\in U$ and let $R$ be the union of
the subcontinua through $x$ missing $T'$. The connected compactum
$\cl R$ meets $T'$. Otherwise the component of $x$ in the closed
complement of an open neighbourhood of $T'$ with closure disjoint
from $\cl R$ would be contained in $R$ and meet that neighbourhood's
boundary. If $\cl R$ contains $P$, some member of the union meets
$V$. Otherwise \eqref{eq:dich} applies to $\cl R$. Join it at a
point of contact to a proper subcontinuum of $T'$ meeting $V$ as
in the first case. This proves the claim.

Fix $p_0\in P$. For every pair of disjoint nonempty basic open
sets of $Y$, the second containing $p_0$, take open representatives
in $\beta Y$ and a corresponding $J'_n$ from the claim. There is
a continuous $h_n:\beta Y\to[0,1]$ zero on $J'_n$ and positive
on $Y\setminus J'_n$. Use normality to separate individual points
from $J'_n$, then take a positive summable combination using a
countable subcover of $Y\setminus J'_n$. Discard from $P$ the point
$p_0$, the $J'_n$ and a countable dense sequence. Apply the pointwise
bound to the integer ceilings of $1/h_n(p)$ on the remaining points.
An uncountable $P'$ remains whose closure in $\beta Y$ misses
every $J'_n$.

If $Y\setminus P'$ were separated, take the pair of basic open sets
witnessing opposite colours at some point and at $p_0$. Choose an
open neighbourhood of $J'_n$ whose closure misses $\cl{P'}$.
Extend the colouring on the trace of this closed neighbourhood
first to $Y$ and then to $\beta Y$ as before. Inside the open
neighbourhood it is binary by density and takes opposite colours
on $J'_n$ by the two open representatives. This is impossible.
Again $Y\setminus P'$ is dense and connected, a contradiction.

Both sides of any connected partition have countable common boundary
by the closure bound. For every pair of basic open sets which can
lie in opposite interiors, fix one witnessing partition. This
countable family splits every uncountable set into two parts meeting
the interiors uncountably, by second countability. If a set of size
$\kappa$ of uncountable cofinality has no split as stated, discard
the smaller side and the boundary for each of these partitions.
Fewer than $\kappa$ points are lost and the remainder cannot be
split by the family, a contradiction.
\end{proof}

\begin{corollary}
Under \eqref{eq:M}, some countable subset of $Y$ meets every
nondegenerate connected subset. In particular, any pairwise disjoint
family of such subsets is at most countable.
\end{corollary}
\begin{proof}
Take the union of the common boundaries in Theorem~\ref{th:parts}.
A connected subset avoiding it stays on one side of each partition,
hence is countable. A nondegenerate connected metric space is
uncountable by the distance-function argument.
\end{proof}

\begin{proposition}\label{prop:mandatory}
Assume in addition that $\cov(\mathcal M)>\aleph_1$. There is a
countable family of closed sets covering all but countably many points
of $Y$, each of the form
\[
 M(C,U,V)=\bigcap\{D\in\mathcal L:D\subseteq C,\
                 D\cap U\ne\varnothing,\ D\cap V\ne\varnothing\},
\]
where $\mathcal L$ is a countable family of closed nondegenerate
connected subsets containing $Y$ as a member, $C\in\mathcal L$,
and $U,V$ are disjoint basic open sets meeting $C$.
For each such triple, every connected $A\subseteq C$ meeting
$U,V$ satisfies $M(C,U,V)\subseteq\cl A$.
\end{proposition}
\begin{proof}
Build $\mathcal L$ from $Y$ in countably many rounds. For every
previous $C$ and basic open sets $U,V,W'$ choose, when possible,
a connected subset of $C$ meeting $U,V$ and missing $W'$, and add
its closure. Here $U,V$ are disjoint. Closedness of $C$ and
openness of $W'$ preserve the conditions. If a point of $M(C,U,V)$
missed $\cl A$, use a basic neighbourhood $W'$ of the point missing
$A$. The chosen witness would exclude the point from $M(C,U,V)$.

Suppose the uncovered set contains a set $P$ of size $\aleph_1$
disjoint from a fixed countable dense sequence. For each disjoint
nonempty basic pair, start at $Y$ and successively choose smaller
members of $\mathcal L$ meeting both open sets, allowing repetitions.
Enumerate the available choices at every node by $\N$. For each
$p\in P$ the condition that some chosen set miss $p$ is open dense
in the resulting Baire space of instructions, by the definition of
the uncovered set. The covering-number assumption supplies an
instruction sequence meeting all these conditions for that pair.

For every $p\in P$ record the first omission time in each basic pair.
The pointwise bound gives an uncountable $P'\subseteq P$ and a
finite time in each row by which all of $P'$ is omitted. The chosen
connected set at that time still meets both open sets. Hence no
separation of $Y\setminus P'$ can be witnessed by basic open sets.
This contradicts the closure bound since the dense sequence remains.
\end{proof}

\subsection{The countable-complement condition}
We finish by comparing the starting point of the construction with
its conclusion. Consider a nondegenerate connected separable metric
space $M$ with the property
\begin{equation}\tag{R}\label{eq:R}
 A\subseteq M,\quad A\ \text{connected},\quad |A|>1
 \quad\Longrightarrow\quad |M\setminus A|\le\aleph_0.
\end{equation}
The following observation uses neither \eqref{eq:H} nor any
compactification hypothesis.

\begin{proposition}\label{prop:rudin}
If $M$ satisfies \eqref{eq:R}, then every nondegenerate connected
subset is dense, deletion of any finite set preserves connectedness,
and $\mathfrak b=\aleph_1$.
\end{proposition}
\begin{proof}
Every nonempty open set contains a ball whose distances from its
centre fill a nontrivial interval, by connectedness. Hence every
nonempty open set is uncountable. This proves density. If
$M\setminus\{p\}=U\sqcup V$ were a separation, both $U\cup\{p\}$
and $V\cup\{p\}$ would be connected. Indeed a clopen piece of either
missing $p$ would also be clopen in $M$. Thus both $U$ and $V$ would
be countable by \eqref{eq:R}. This is impossible. The same argument
can be iterated since \eqref{eq:R} passes to every nondegenerate
connected subset.

In the proof of Theorem~\ref{th:parts} the only uses of \eqref{eq:H}
and $2^{\aleph_1}>\ccont$ are through the countability of
$\cl A\setminus A$ for connected $A$. This follows directly from
\eqref{eq:R}. Hence if $\mathfrak b>\aleph_1$, part~\textup{(ii)}
of that proof, applied with $P=M$, gives two disjoint uncountable
connected sets, contradicting \eqref{eq:R}. A countable family
$(f_i)$ is eventually bounded by $n\mapsto\max_{i\le n}f_i(n)$,
so $\mathfrak b\ge\aleph_1$.
\end{proof}

One possible strategy for obtaining \eqref{eq:H} is to start with
\eqref{eq:R} and arrange a homeomorphism onto the complement of every
countable deletion that preserves connectedness. In an ambient space
of cardinality $\ccont$ there are only $\ccont$ countable sets to
consider. Under CH one can list them in order type $\omega_1$,
with countably many earlier requirements at each stage. This
enumeration alone gives no extension theorem for the required maps.
When $\ccont>\aleph_1$, even the countability of the earlier
requirements is lost.

The construction in Sections~\ref{sec:tree}--\ref{sec:limit}
uses a different finiteness principle. A possible conflict between
assignments is witnessed by a \emph{finite} word, so only the codes
of the finitely many requests appearing in that word must be separated
at one time. Once the heights have been fixed, each individual tree
extension uses countably many steps. The copies $X_{S_t}$ in
Section~\ref{sec:structure} show how far this permits us to depart
from \eqref{eq:R}. Whether three can be replaced by two in
Theorem~\ref{th:main} is left open here. One dimension for the ambient
Euclidean space is impossible, since a nondegenerate interval contains
both a compact interval and an open interval.

\section{Formal verification and scope}\label{sec:formal}
The accompanying Lean development uses Lean~4.36.0 and
\href{https://github.com/leanprover-community/mathlib4/tree/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{Mathlib at revision \lean{fc4f59e577fe}}.
The propositions in \lean{Problem910.lean} were elaborated separately
from the proof. For a second comparison, the question was elaborated
with the public imports of the pinned Formal Conjectures project
\cite{FC}. Lean checked the equality of the two propositions by
reflexivity. The proof does not import the database's conjecture
declaration. In particular it is the negation of the universal
assertion that is proved.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Declaration in the accompanying development\\
\midrule
Three-dimensional witness & \lean{ZFC910.counterexample3_dimension}\\
Negation of 910(i) & \lean{Answer910.negative}\\
Counting and nested copies & \lean{Answer910.exact_size}\\
Compact sets and paths & \lean{Answer910.punctiform}\\
Non-cut points and fibres & \lean{Answer910.structure_three}\\
Deletion and partitions & \lean{Answer910.hereditary}\\
Joint model and category & \lean{ZFC910.constructed_model}\\
\bottomrule
\end{tabular}
\end{center}

The combined source \lean{Erdos910iFull.lean} imports only Mathlib
modules. The nine source modules and the combined file were checked
separately. A single export of sixteen declarations and their
dependencies was accepted locally by \lean{leanchecker},
\lean{leanchecker-paranoid}, Lean4Lean and Nanoda. The two latter
programs reported 28,087 and 29,862 declarations, respectively, using
their own counting conventions. The only axiom declarations in the
export were \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. The code uses no additional set-theoretic
hypothesis. These statements concern the classical Lean formalization.
No translation into the first-order language of set theory is claimed.

Theorem~\ref{th:free} and Corollary~\ref{cor:transport} are verified
in the separate file \lean{FreeLine.lean} by
\lean{ZFC910.Digit.freeRealLine} and
\lean{ZFC910.Digit.simultaneousRealLine}, respectively. The general topological arguments of
Sections~\ref{sec:compact} and~\ref{sec:part} are paper proofs and
lie outside the exported declarations. The same applies to the
comparison with alternative height assignments in Section~\ref{sec:category}.
The presentation above uses ordinary mathematical notation and sometimes
combines several formal steps.

\paragraph{Computational assistance.}
OpenAI Codex was used in developing the construction, writing and
testing the Lean proofs, and preparing this manuscript. The accompanying
source and verification records permit independent inspection of the
statements and proof terms.

\end{document}